\documentclass[11pt]{article}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{criterion}[theorem]{Criterion}
\newtheorem{inputtheorem}[theorem]{Input theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Kol}{\mathrm d_{\mathrm K}}
\newcommand{\TV}{\mathrm d_{\mathrm{TV}}}
\newcommand{\Cyc}{\operatorname{Cyc}}
\newcommand{\cL}{\mathcal L}

\title{A Sharp Berry--Esseen Theorem and First Edgeworth Expansion\\
       for the Erd\H{o}s--Tur\'an Law of Comparable-Rate Luce Permutations}
\author{Christopher D. Long}
\date{1 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\sigma_n$ be the Luce permutation induced by independent exponential
clocks whose rates, after a common rescaling, lie in $[1,\kappa]$ for one
fixed $\kappa<\infty$, and put $L=\log n$.  The companion paper proves the
Erd\H{o}s--Tur\'an central limit theorem for $\log\ord(\sigma_n)$.  This
quantitative supplement proves the natural Berry--Esseen rate and the first
Edgeworth expansion for the actual permutation order.

The original switching characteristic-function argument first gives the
sharp proxy estimate
\[
 \mathrm d_{\mathrm K}\!\left(
 \frac{B_n^\circ-\mu_n}{\sqrt{v_n}},N(0,1)\right)
 =O_\kappa(L^{-1/2}).
\]
A fixed-order multi-clock identity also yields all fixed moments of the
product--least-common-multiple remainder and, independently, the
almost-sharp family $O_{\kappa,\varepsilon}(L^{-1/2+\varepsilon})$.

For the endpoint theorem we use four additional modules.  A free-depth
finite-endpoint theorem, specialized to terminal depth
$m\asymp\log(1/\delta)$, gives polynomial product--Poisson approximation of
the complete intermediate cycle vector, jointly with passive marks.  A
prime-power linearization replaces the small-prime part of the nonlinear
least-common-multiple correction by a linear cycle statistic.  The resulting
independent compound-Poisson statistic admits a first Edgeworth expansion;
an extended logarithmic Fourier window reduces the smoothing remainder to
$O((\log L)^2/L)$.  Finally, Poisson Poincar\'e, fixed-order graph estimates,
and a residual-gap argument control the centered submacroscopic and
macroscopic arithmetic remainders.

Writing $O_n=\ord(\sigma_n)$ and $m_n=\Ee\log O_n$, we prove
\[
 \mathrm d_{\mathrm K}\!\left(
 \frac{\log O_n-m_n}{\sqrt{L^3/3}},N(0,1)\right)
 \le \frac{C_\kappa}{\sqrt L},
\]
and, uniformly in $x$,
\[
 \Pp\!\left\{
 \frac{\log O_n-m_n}{\sqrt{L^3/3}}\le x
 \right\}
 =\Phi(x)-\frac{\sqrt3}{8}(x^2-1)\varphi(x)L^{-1/2}
 +O_\kappa\!\left(L^{-3/5}(\log L)^{1/5}\right).
\]
The resulting Kolmogorov distance is asymptotic to
$\sqrt{3}/(8\sqrt{2\pi L})$.  The exact mean is essential
at this precision; an explicit deterministic center accurate to $o(L)$ is
not supplied here.
\end{abstract}

\tableofcontents

\section{Introduction and theorem map}

For a permutation $\pi\in S_n$,
\[
 \ord(\pi)=\lcm\{\text{cycle lengths of }\pi\}.
\]
The classical theorem of Erd\H{o}s and Tur\'an states that the logarithm of
the order of a uniform random permutation is asymptotically Gaussian on
the $(\log n)^{3/2}$ scale~\cite{ErdosTuran1967}.  Barbour and Tavar\'e
proved an $O((\log n)^{-1/2})$ bound under the Ewens law, using the
deterministic center $\frac{\theta}{2}(\log n)^2-\theta\log n\log\log n$
\cite[Theorem~1.2]{BarbourTavare1994}. At $\theta=1$ this includes the
equal-rate Luce model. For that case Zacharovas
\cite[Theorem~3]{Zacharovas2004} proved the same exact-mean first
correction with the sharper remainder $O((\log L/L)^{2/3})$, where
$L=\log n$. The contribution here is uniformity over arbitrary label
rates of bounded ratio. Related estimates for permutation laws weighted by cycle counts
are given in \cite{StormZeindler2015}, and logarithmic combinatorial
structures are treated in \cite{ABT2003}.

The companion paper~\cite{LongOrder2026} establishes the qualitative
Erd\H{o}s--Tur\'an law for every comparable-rate Luce triangular array:
if, after a common rescaling,
\[
 1\le \theta_{n,i}\le\kappa,
\]
then
\[
 \frac{\log\ord(\sigma_n)-\frac12(\log n)^2}
 {\sqrt{\frac13(\log n)^3}}
 \Rightarrow N(0,1).
\]
Chatterjee, Diaconis and Kim ask for the distribution of the order of a
Luce permutation \cite[p.~140]{ChatterjeeDiaconisKim2024}. For comparable
rates the companion paper gives its Gaussian log-order limit. The present
paper refines that partial answer through the first non-Gaussian term.

Throughout, put
\[
 L=\log n,
 \qquad
 b_n=\lceil L^3\rceil,
 \qquad
 U_n=\left\lfloor\frac{n}{L^{A_0}}\right\rfloor,
\]
where $A_0$ is chosen sufficiently large in terms of $\kappa$ and the
polynomial accuracy required below.  For $b_n<r\le U_n$, write
\[
 a_{n,r}=\frac{n}{r(n-r)},
 \qquad
 w_r=\log r,
\]
and define
\begin{align*}
 B_n^\circ&=\sum_{b_n<r\le U_n}w_rC_{n,r},\\
 \mu_n&=\sum_{b_n<r\le U_n}a_{n,r}w_r,\\
 v_n&=\sum_{b_n<r\le U_n}a_{n,r}w_r^2.
\end{align*}
Also put
\[
 O_n=\ord(\sigma_n),
 \qquad
 m_n=\Ee\log O_n,
 \qquad
 R_n=\log O_n-B_n^\circ.
\]

The previously established checkpoint hierarchy is retained because it uses
weaker endpoint input and supplies the fixed-order arithmetic estimates used
again in the sharp proof.

\begin{theorem}[Sharp checkpoint for the additive proxy]
\label{thm:proxy}
For every fixed $\kappa<\infty$,
\[
 \Kol\!\left(
 \frac{B_n^\circ-\mu_n}{\sqrt{v_n}},N(0,1)\right)
 \le \frac{C_\kappa}{\sqrt L}.
\]
\end{theorem}

\begin{theorem}[$L^1$ quantitative order checkpoint]
\label{thm:order-checkpoint}
One has
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_\kappa L^{-1/4}\sqrt{\log L}.
\]
The same bound holds after replacing $m_n$ and $\sqrt{v_n}$ by
$\frac12L^2$ and $\sqrt{L^3/3}$, respectively.
\end{theorem}

\begin{theorem}[Second-moment convergence checkpoint]
\label{thm:order-second-checkpoint}
One has
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_\kappa L^{-1/3}(\log L)^{2/3}.
\]
The same rate holds with centering $\frac12L^2$ and scale
$\sqrt{L^3/3}$.
\end{theorem}

\begin{theorem}[All fixed moments of the order remainder]
\label{thm:R-all-moments}
For every fixed integer $k\ge1$, uniformly over all comparable-rate
triangular arrays and for all sufficiently large $n$,
\[
 \Ee|R_n|^k\le C_{\kappa,k}L^k(\log L)^k.
\]
Consequently,
\[
 \|R_n-\Ee R_n\|_k\le C_{\kappa,k}L\log L.
\]
\end{theorem}

\begin{theorem}[Fixed-moment quantitative order laws]
\label{thm:order-fixed-moments}
For every fixed integer $k\ge1$,
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_{\kappa,k}\left[
 L^{-1/2}+L^{-k/(2(k+1))}(\log L)^{k/(k+1)}
 \right].
\]
The same bound holds after replacing $m_n$ and $\sqrt{v_n}$ by
$\frac12L^2$ and $\sqrt{L^3/3}$, respectively.
\end{theorem}

\begin{corollary}[Almost-sharp Berry--Esseen law]
\label{cor:order-almost-sharp}
For every fixed $\varepsilon>0$,
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_{\kappa,\varepsilon}L^{-1/2+\varepsilon}.
\]
The same rate holds with the classical leading centering and scale.
\end{corollary}

The new endpoint results are the following.

\begin{theorem}[Polynomial passive-mark product--Poisson approximation]
\label{thm:poly-pp}
Let
\[
 \xi_n=(C_{n,r})_{b_n<r\le U_n}.
\]
For every fixed $Q>0$, after choosing $A_0=A_0(\kappa,Q)$ sufficiently
large,
\[
 \TV\!\left(
 \cL(\xi_n),
 \bigotimes_{b_n<r\le U_n}\Pois(a_{n,r})
 \right)
 \le C_{\kappa,Q}L^{-Q}.
\]
More generally the same estimate holds jointly with any standard-Borel,
permutation-measurable passive mark that is unchanged by every good core
split.  In particular it holds jointly with
\[
 K_n^+=\sum_{r>U_n}C_{n,r},
\]
and the Poisson core is independent of the copied mark on the comparison
space.
\end{theorem}

\begin{theorem}[Sharp Berry--Esseen law for the order]
\label{thm:sharp-order}
Uniformly over all comparable-rate triangular arrays,
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{L^3/3}},N(0,1)\right)
 \le \frac{C_\kappa}{\sqrt L}.
\]
\end{theorem}

\begin{theorem}[First Edgeworth expansion]
\label{thm:edgeworth-order}
Uniformly in $x\in\mathbb R$ and uniformly over all comparable-rate
triangular arrays,
\begin{equation}
\label{eq:edgeworth-main}
 \Pp\!\left\{
 \frac{\log O_n-m_n}{\sqrt{L^3/3}}\le x
 \right\}
 =\Phi(x)-\frac{\sqrt3}{8}(x^2-1)\varphi(x)L^{-1/2}
 +O_\kappa\!\left(L^{-3/5}(\log L)^{1/5}\right).
\end{equation}
\end{theorem}

\begin{corollary}[The asymptotic Kolmogorov constant]
\label{cor:sharp-lower}
One has
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{L^3/3}},N(0,1)\right)
 =
 \frac{\sqrt3}{8\sqrt{2\pi L}}
 +O_\kappa\!\left(L^{-3/5}(\log L)^{1/5}\right).
\]
\end{corollary}

\subsection*{Dependency map}

The checkpoint hierarchy through Corollary~\ref{cor:order-almost-sharp}
uses the square-root-depth switching input isolated in the original
supplement.  The sharp and Edgeworth theorems additionally use the
free-depth finite-endpoint theorem proved in the switching manuscript
\cite{LongSwitch2026}.  Its linear-depth specialization supplies arbitrary
polynomial endpoint accuracy.  The remaining ingredients---the passive-mark
Campbell--Stein argument, the independent Poisson Edgeworth analysis, the
prime-power linearization, and the centered remainder estimates---are proved
below.

\section{Imported switching and arithmetic inputs}

The model and notation are those of~\cite{LongOrder2026}.  Let
$X_{n,i}\sim\operatorname{Exp}(\theta_{n,i})$ be independent and let
$\sigma_n(i)$ be the rank of $X_{n,i}$.  Write $C_{n,r}$ for the number of
$r$-cycles and $L_n(i)$ for the cycle length containing $i$.  For distinct
labels $i,j$, define the clock-swap factor
\[
 R_{ij}=\exp\{-(\theta_{n,i}-\theta_{n,j})(X_{n,j}-X_{n,i})\},
\]
and the switching intensity
\[
 S_{n,r}=\sum_{i:L_n(i)>r}R_{i,\sigma_n^r(i)}.
\]

Fix $1<p<\lambda_\kappa$, where
\[
 \lambda_\kappa=
 \begin{cases}
 \infty,&\kappa=1,\\
 \kappa/(\kappa-1),&\kappa>1,
 \end{cases}
\]
and put $\beta=1-1/p$.  We choose
\begin{equation}
\label{eq:A0-large}
 A_0>\max\left\{32\kappa^2,\frac4\beta,4\right\}.
\end{equation}
This is far from optimized; it is chosen only to make all polynomial
endpoint errors smaller than the reset error.

We use the following theorem-level interface from the companion paper.

\begin{inputtheorem}[Quantitative switching ODE]
\label{input:ode}
Let
\[
 Z_n(s)=\Ee e^{sB_n^\circ},
 \qquad
 H_n(s)=\sum_{b_n<r\le U_n}a_{n,r}w_re^{sw_r}.
\]
For every $s$ on the imaginary axis,
\begin{equation}
\label{eq:ode}
 Z_n'(s)=H_n(s)Z_n(s)+E_n(s).
\end{equation}
Moreover,
\begin{equation}
\label{eq:ode-error-raw}
 \sup_{\xi\in\mathbb R}|E_n(i\xi)|
 \le
 \sum_j\log(2a_j)
 \sup_{a_j\le r<2a_j}
 \Ee\left|\frac{S_{n,r}}n-1\right|
 +C_\kappa L^{2-A_0\beta},
\end{equation}
where $a_j=2^jb_n$ and the sum is over $a_j\le U_n$.
The one-block estimate and its explicit endpoint error imply
\begin{equation}
\label{eq:ode-error}
 \mathfrak e_n:=\sup_{\xi\in\mathbb R}|E_n(i\xi)|
 \le C_\kappa L\exp\{-c_\kappa\sqrt{\log L}\}.
\end{equation}
\end{inputtheorem}

\begin{proof}[Derivation of the final bound]
The proof of the weighted dyadic estimate in~\cite{LongOrder2026} splits
the one-block error into a reset term and terms carrying positive powers of
$\delta_j=4a_j/n$, together with superpolynomially small environment
failures.  The reset contribution is
\[
 C L(1+\sqrt{\log L})
 e^{-c\sqrt{A_0\log L}},
\]
which is bounded by $CL e^{-c'\sqrt{\log L}}$ after changing constants.
After the exponent $1/(2\kappa)$ from the truncation optimization, the
smallest positive power of $\delta_j$ is at least
$\delta_j^{1/(8\kappa^2)}$.  The choice~\eqref{eq:A0-large} makes the
weighted sum of every such term $O(L^{-2})$.  The terms containing
$(na_j)^{-1/2}$ and the environment failures are smaller.  Finally,
$L^{2-A_0\beta}=O(L^{-2})$.  This proves~\eqref{eq:ode-error}.
\end{proof}

We also import the arithmetic comparison from the companion paper.

\begin{inputtheorem}[Truncation and product--LCM discrepancy]
\label{input:arithmetic}
Let
\[
 B_n=\sum_{r=1}^n(\log r)C_{n,r},
\]
and let
\[
 O_n=\ord(\sigma_n),
 \qquad
 O_n^\circ=\lcm\{r:b_n<r\le U_n,\ C_{n,r}>0\}.
\]
Define
\[
 \Delta_n=B_n-B_n^\circ,
 \qquad
 G_n=B_n^\circ-\log O_n^\circ.
\]
Then
\begin{equation}
\label{eq:defect-means}
 \Ee\Delta_n+\Ee G_n\le C_\kappa L\log L.
\end{equation}
If
\[
 R_n=\log O_n-B_n^\circ,
\]
then deterministically
\begin{equation}
\label{eq:R-sandwich}
 -G_n\le R_n\le\Delta_n,
 \qquad
 |R_n|\le\Delta_n+G_n.
\end{equation}
\end{inputtheorem}

The first input contains the entire probabilistic switching approximation
needed for Theorem~\ref{thm:proxy}; the second contains the full arithmetic
information used for Theorem~\ref{thm:order-checkpoint}.

\section{Deterministic exponent sums and the ideal proxy}

For fixed $k\ge1$, put
\[
 \rho_{k,n}=\sum_{b_n<r\le U_n}a_{n,r}w_r^k.
\]
Thus $\rho_{1,n}=\mu_n$ and $\rho_{2,n}=v_n$.

\begin{lemma}[Exponent sums]
\label{lem:rho}
For every fixed integer $k\ge1$,
\begin{equation}
\label{eq:rho}
 \rho_{k,n}=\frac{L^{k+1}}{k+1}+O_k(L^k\log L).
\end{equation}
In particular,
\begin{align}
 \mu_n&=\frac12L^2+O(L\log L),\label{eq:mu-asymp}\\
 v_n&=\frac13L^3+O(L^2\log L),\label{eq:v-asymp}\\
 \rho_{3,n}&=\frac14L^4+O(L^3\log L),\label{eq:rho3}\\
 \rho_{4,n}&=\frac15L^5+O(L^4\log L).\label{eq:rho4}
\end{align}
\end{lemma}

\begin{proof}
Use the exact identity
\[
 a_{n,r}=\frac1r+\frac1{n-r}.
\]
Since $U_n=o(n)$,
\[
 \sum_{b_n<r\le U_n}\frac{(\log r)^k}{n-r}
 \le C\frac{U_nL^k}{n}
 =O(L^{k-A_0}).
\]
Integral comparison gives
\[
 \sum_{b_n<r\le U_n}\frac{(\log r)^k}{r}
 =\frac{(\log U_n)^{k+1}-(\log b_n)^{k+1}}{k+1}
 +O_k(1).
\]
Now
\[
 \log U_n=L-A_0\log L+O(1),
 \qquad
 \log b_n=3\log L+O(1),
\]
and expansion proves~\eqref{eq:rho}.
\end{proof}

Let $(N_{n,r})_{b_n<r\le U_n}$ be independent Poisson variables with
\[
 N_{n,r}\sim\Pois(a_{n,r}),
\]
and define the ideal compound-Poisson statistic
\[
 Y_n^\circ=\sum_{b_n<r\le U_n}w_rN_{n,r}.
\]
Its mean is $\mu_n$, its variance is $v_n$, and its centered characteristic
function is
\begin{equation}
\label{eq:ideal-cf}
 \psi_n(t)=
 \exp\left\{
 \sum_{b_n<r\le U_n}a_{n,r}
 \left(e^{itw_r/\sqrt{v_n}}-1-\frac{itw_r}{\sqrt{v_n}}\right)
 \right\}.
\end{equation}

\begin{proposition}[Ideal standardized cumulants]
\label{prop:cumulants}
For every fixed $j\ge3$, the $j$th standardized cumulant of $Y_n^\circ$
is
\[
 \frac{\rho_{j,n}}{v_n^{j/2}}
 =\frac{3^{j/2}}{j+1}L^{1-j/2}(1+o(1)).
\]
In particular,
\begin{align*}
 \frac{\rho_{3,n}}{v_n^{3/2}}
 &=\frac{3\sqrt3}{4}L^{-1/2}(1+o(1)),\\
 \frac{\rho_{4,n}}{v_n^2}
 &=\frac95L^{-1}(1+o(1)).
\end{align*}
\end{proposition}

\begin{proof}
For a Poisson variable, every cumulant equals its mean.  Cumulants add over
independent summands, so the $j$th cumulant of $Y_n^\circ$ is
$\rho_{j,n}$.  Apply Lemma~\ref{lem:rho}.
\end{proof}

\begin{remark}
Proposition~\ref{prop:cumulants} identifies the natural first Edgeworth
scale of the ideal proxy.  It does not, by itself, prove a Kolmogorov lower
bound for $B_n^\circ$ or for $\log O_n$, because transferring a first
Edgeworth coefficient requires an error smaller than $L^{-1/2}$ and
control of the arithmetic remainder at the level of third cumulants.
\end{remark}

\section{A sharp Berry--Esseen bound for the additive proxy}

Let
\[
 \phi_n(t)=\Ee\exp\left\{
 \frac{it(B_n^\circ-\mu_n)}{\sqrt{v_n}}
 \right\}.
\]
Write
\[
 \Psi_n(s)=\sum_{b_n<r\le U_n}a_{n,r}(e^{sw_r}-1).
\]
Then the ideal characteristic function in~\eqref{eq:ideal-cf} is
\[
 \psi_n(t)=e^{-it\mu_n/\sqrt{v_n}}
 e^{\Psi_n(it/\sqrt{v_n})}.
\]

We use the standard Esseen smoothing inequality in the form
\begin{equation}
\label{eq:esseen}
 \Kol(X,N(0,1))
 \le C\int_{-T}^T
 \frac{|\phi_X(t)-e^{-t^2/2}|}{|t|}\dd t
 +\frac{C}{T},
\end{equation}
where the integrand at zero is interpreted by continuity; see, for
example,~\cite[Chapter~V]{Petrov1975}.

\begin{lemma}[Gaussian window for the ideal exponent]
\label{lem:gaussian-window}
There are constants $c_0,c_1,C>0$ such that, with
\[
 T_n=c_0\sqrt L,
\]
the following hold for all sufficiently large $n$ and $|t|\le T_n$:
\begin{align}
 \log|\psi_n(t)|&\le-c_1t^2,\label{eq:ideal-decay}\\
 |\psi_n(t)-e^{-t^2/2}|
 &\le C L^{-1/2}|t|^3e^{-c_1t^2}.
 \label{eq:ideal-normal-cf}
\end{align}
\end{lemma}

\begin{proof}
Put
\[
 x_{n,r}=\frac{w_r}{\sqrt{v_n}}.
\]
By~\eqref{eq:v-asymp},
\[
 \max_{r\le U_n}x_{n,r}\le\frac{C}{\sqrt L}.
\]
Choose $c_0$ so small that
\[
 |t|x_{n,r}\le\theta_0<\frac\pi2
\]
whenever $|t|\le T_n$.  On this interval,
$1-\cos y\ge c y^2$.  Hence
\[
 \log|\psi_n(t)|
 =-\sum_ra_{n,r}(1-\cos(tx_{n,r}))
 \le-c t^2\sum_ra_{n,r}x_{n,r}^2
 =-ct^2,
\]
which proves~\eqref{eq:ideal-decay}.

Let
\[
 \chi_n(t)=\log\psi_n(t).
\]
Taylor's formula and $|tx_{n,r}|\le\theta_0$ give
\begin{align*}
 \left|\chi_n(t)+\frac12t^2\right|
 &\le C|t|^3\sum_ra_{n,r}|x_{n,r}|^3\\
 &=C|t|^3\frac{\rho_{3,n}}{v_n^{3/2}}
 \le C L^{-1/2}|t|^3.
\end{align*}
Moreover, both $\Re\chi_n(t)$ and $-t^2/2$ are at most $-ct^2$ after
possibly decreasing $c$.  The integral identity
\[
 e^{\chi_n(t)}-e^{-t^2/2}
 =\left(\chi_n(t)+\frac12t^2\right)
 \int_0^1
 e^{s\chi_n(t)-(1-s)t^2/2}\dd s
\]
therefore yields~\eqref{eq:ideal-normal-cf}.
\end{proof}

\begin{lemma}[Frequency-uniform switching comparison]
\label{lem:switch-cf}
For $|t|\le T_n$,
\begin{equation}
\label{eq:switch-cf}
 |\phi_n(t)-\psi_n(t)|
 \le C\frac{\mathfrak e_n}{\sqrt{v_n}}
 \min\{|t|,|t|^{-1}\},
\end{equation}
where the right side is interpreted as zero at $t=0$.
\end{lemma}

\begin{proof}
The ODE~\eqref{eq:ode}, with $Z_n(0)=1$, gives
\[
 Z_n(s)=e^{\Psi_n(s)}
 \left[1+\int_0^s e^{-\Psi_n(z)}E_n(z)\dd z\right].
\]
Take $s=it/\sqrt{v_n}$ and, by symmetry, assume $t\ge0$.  Parameterizing
$z=iu/\sqrt{v_n}$ gives
\begin{align*}
 |\phi_n(t)-\psi_n(t)|
 \le\frac{\mathfrak e_n}{\sqrt{v_n}}
 \int_0^t
 \exp\left\{
 \Re\left[
 \Psi_n(it/\sqrt{v_n})-\Psi_n(iu/\sqrt{v_n})
 \right]\right\}\dd u.
\end{align*}
For $0\le u\le t\le T_n$, all phases lie in $[0,\theta_0]$.  Since
$\sin y\ge cy$ there,
\[
 \cos(tx)-\cos(ux)\le-c(t^2-u^2)x^2.
\]
Summing with $x=x_{n,r}$ gives
\[
 \Re\left[
 \Psi_n(it/\sqrt{v_n})-\Psi_n(iu/\sqrt{v_n})
 \right]
 \le-c(t^2-u^2),
\]
because $\sum_ra_{n,r}x_{n,r}^2=1$.  Thus the integral is at most $t$
when $t\le1$, while for $t\ge1$,
\[
 \int_0^t e^{-c(t^2-u^2)}\dd u
 \le\int_0^t e^{-ct(t-u)}\dd u
 \le\frac{C}{t}.
\]
This proves~\eqref{eq:switch-cf}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proxy}]
Apply~\eqref{eq:esseen} with $T=T_n$.  Split
\[
 \phi_n(t)-e^{-t^2/2}
 =\bigl(\phi_n(t)-\psi_n(t)\bigr)
 +\bigl(\psi_n(t)-e^{-t^2/2}\bigr).
\]
By Lemma~\ref{lem:switch-cf},
\begin{align*}
 \int_{-T_n}^{T_n}
 \frac{|\phi_n(t)-\psi_n(t)|}{|t|}\dd t
 &\le C\frac{\mathfrak e_n}{\sqrt{v_n}}
 \left(\int_0^1\dd t+\int_1^{T_n}\frac{\dd t}{t^2}\right)\\
 &\le C\frac{\mathfrak e_n}{\sqrt{v_n}}
 =o(L^{-1/2})
\end{align*}
by~\eqref{eq:ode-error} and~\eqref{eq:v-asymp}.  Lemma
\ref{lem:gaussian-window} gives
\[
 \int_{-T_n}^{T_n}
 \frac{|\psi_n(t)-e^{-t^2/2}|}{|t|}\dd t
 \le\frac{C}{\sqrt L}
 \int_{\mathbb R}t^2e^{-ct^2}\dd t
 \le\frac{C}{\sqrt L}.
\]
Finally, $T_n^{-1}=O(L^{-1/2})$.  Theorem~\ref{thm:proxy} follows.
\end{proof}

\begin{remark}[The reset depth is not rate-limiting]
The estimate~\eqref{eq:ode-error} implies
\[
 \frac{\mathfrak e_n}{\sqrt{v_n}}
 \le C_\kappa e^{-c_\kappa\sqrt{\log L}}L^{-1/2}
 =o(L^{-1/2}).
\]
Thus the reset depth $m\asymp\sqrt{\log(n/a)}$ used in the main paper is
already sufficient for the proxy Berry--Esseen theorem.  Increasing it to
order $\log(n/a)$ may be useful for stronger process approximations, but it
is unnecessary for Theorem~\ref{thm:proxy}.
\end{remark}

\section{Transfer to the permutation order}

We first record a general perturbation inequality.

\begin{lemma}[Centered $L^1$ transfer]
\label{lem:L1-transfer}
Let $X$ and $Z$ be real random variables, and suppose
\[
 \Kol(X,N(0,1))\le\varepsilon,
 \qquad
 \Ee|Z|\le\delta.
\]
Then
\begin{equation}
\label{eq:L1-transfer}
 \Kol(X+Z,N(0,1))
 \le\varepsilon+C\sqrt\delta.
\end{equation}
\end{lemma}

\begin{proof}
For every $h>0$ and $x\in\mathbb R$,
\begin{align*}
 \Pp(X+Z\le x)
 &\le\Pp(X\le x+h)+\Pp(|Z|>h),\\
 \Pp(X+Z\le x)
 &\ge\Pp(X\le x-h)-\Pp(|Z|>h).
\end{align*}
The normal distribution function is $1/\sqrt{2\pi}$-Lipschitz, so
\[
 \Kol(X+Z,N(0,1))
 \le\varepsilon+Ch+\frac{\delta}{h}.
\]
Choose $h=\sqrt\delta$ when $\delta\le1$; the remaining case is absorbed
by the constant.
\end{proof}

Recall that
\[
 R_n=\log O_n-B_n^\circ,
 \qquad
 m_n=\Ee\log O_n.
\]
By Input Theorem~\ref{input:arithmetic},
\begin{equation}
\label{eq:R-L1}
 \Ee|R_n|\le C_\kappa L\log L.
\end{equation}
At $s=0$, the ODE~\eqref{eq:ode} gives
\begin{equation}
\label{eq:mean-proxy-mismatch}
 |\Ee B_n^\circ-\mu_n|=|E_n(0)|\le\mathfrak e_n.
\end{equation}
Define
\[
 X_n=\frac{B_n^\circ-\mu_n}{\sqrt{v_n}}
\]
and
\begin{equation}
\label{eq:Zn}
 Z_n^*=
 \frac{R_n-\Ee R_n+\mu_n-\Ee B_n^\circ}{\sqrt{v_n}}.
\end{equation}
Then exactly
\begin{equation}
\label{eq:exact-transfer}
 \frac{\log O_n-m_n}{\sqrt{v_n}}=X_n+Z_n^*.
\end{equation}
Moreover, by~\eqref{eq:R-L1},~\eqref{eq:mean-proxy-mismatch}, and
\eqref{eq:v-asymp},
\begin{equation}
\label{eq:Z-L1}
 \Ee|Z_n^*|
 \le\frac{2\Ee|R_n|+\mathfrak e_n}{\sqrt{v_n}}
 \le C_\kappa\frac{\log L}{\sqrt L}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:order-checkpoint}]
Apply Lemma~\ref{lem:L1-transfer} to~\eqref{eq:exact-transfer}, use
Theorem~\ref{thm:proxy}, and then~\eqref{eq:Z-L1}.  This gives
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_\kappa\left(
 L^{-1/2}+\left(\frac{\log L}{\sqrt L}\right)^{1/2}
 \right),
\]
which is the asserted bound.
\end{proof}

\begin{corollary}[Classical centering and scale]
\label{cor:classical}
One has
\[
 \Kol\!\left(
 \frac{\log O_n-\frac12L^2}{\sqrt{L^3/3}},N(0,1)\right)
 \le C_\kappa L^{-1/4}\sqrt{\log L}.
\]
\end{corollary}

\begin{proof}
Equations~\eqref{eq:mu-asymp},~\eqref{eq:R-L1}, and
\eqref{eq:mean-proxy-mismatch} imply
\[
 |m_n-\tfrac12L^2|\le C_\kappa L\log L.
\]
Also,~\eqref{eq:v-asymp} gives
\[
 \frac{\sqrt{v_n}}{\sqrt{L^3/3}}=1+O\left(\frac{\log L}{L}\right).
\]
If $a$ stays in a fixed compact subset of $(0,\infty)$, then
\[
 \sup_x|\Phi((x-b)/a)-\Phi(x)|
 \le C(|a-1|+|b|),
\]
where $\Phi$ is the standard normal distribution function.  Applying this
normal shift-and-scale bound to Theorem~\ref{thm:order-checkpoint}, the
additional error is
\[
 O_\kappa\left(\frac{\log L}{\sqrt L}\right),
\]
which is smaller than $L^{-1/4}\sqrt{\log L}$.
\end{proof}

\section{Moment transfer and the fixed-moment hierarchy}

We first retain the general transfer principle from the first checkpoint.

\begin{lemma}[$L^k$ transfer]
\label{lem:Lk-transfer}
Let $k\ge1$.  If
\[
 \Kol(X,N(0,1))\le\varepsilon,
 \qquad
 \|Z\|_k\le d,
\]
then
\begin{equation}
\label{eq:Lk-transfer}
 \Kol(X+Z,N(0,1))
 \le\varepsilon+C_k d^{k/(k+1)}.
\end{equation}
\end{lemma}

\begin{proof}
For every $h>0$, the proof of Lemma~\ref{lem:L1-transfer} gives
\[
 \Kol(X+Z,N(0,1))
 \le\varepsilon+Ch+\Pp(|Z|>h)
 \le\varepsilon+Ch+\frac{d^k}{h^k}.
\]
Choose $h=d^{k/(k+1)}$.
\end{proof}

\begin{criterion}[Moment-to-rate criterion]
\label{crit:moment-rate}
Suppose that, for a fixed $k\ge1$ and $d\ge0$,
\begin{equation}
\label{eq:R-k}
 \|R_n-\Ee R_n\|_k
 \le C_{\kappa,k}L(\log L)^d.
\end{equation}
Then
\begin{equation}
\label{eq:rate-k}
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_{\kappa,k}
 \left[
 L^{-1/2}
 +L^{-k/(2(k+1))}(\log L)^{dk/(k+1)}
 \right].
\end{equation}
\end{criterion}

\begin{proof}
By~\eqref{eq:exact-transfer}, the perturbation of the proxy is
\[
 Z_n^*=\frac{R_n-\Ee R_n+\mu_n-\Ee B_n^\circ}{\sqrt{v_n}}.
\]
The deterministic mean mismatch satisfies
$|\mu_n-\Ee B_n^\circ|\le\mathfrak e_n=o(L)$, while
$\sqrt{v_n}\asymp L^{3/2}$.  Divide~\eqref{eq:R-k} by $\sqrt{v_n}$ and
apply Lemma~\ref{lem:Lk-transfer} together with
Theorem~\ref{thm:proxy}.
\end{proof}

The next section supplies factorial domination for every fixed number of
cycles.  Section~\ref{sec:variance} gives the transparent $k=2$ case, and
Section~\ref{sec:all-moments} proves~\eqref{eq:R-k} with $d=1$ for every
fixed integer $k\ge1$.

\section{A fixed-order multi-clock switching theorem}
\label{sec:multiclock}

The two-clock one-cycle identity and the three-clock identity of the
companion paper are the first cases of a general finite-order construction.
The four-cycle case gives the variance checkpoint, while the full fixed-$q$
statement is the input needed for the all-moment argument.

For a coordinate permutation $\tau\in S_n$, define
\[
 (T_\tau x)_a=x_{\tau(a)}
\]
and, if $p_n$ is the joint density of the independent clocks, put
\begin{equation}
\label{eq:Rtau-general}
 R_\tau(x)=\frac{p_n(T_\tau x)}{p_n(x)}
 =\exp\left\{\sum_{a=1}^n
 \theta_{n,a}(x_a-x_{\tau(a)})\right\}.
\end{equation}
Then
\begin{equation}
\label{eq:tau-cov-general}
 \Ee\bigl[R_\tau(X)F(T_\tau X)\bigr]=\Ee F(X)
\end{equation}
for every nonnegative measurable $F$.

Give the labels a deterministic total order by sorting first by decreasing
rate and then by increasing label.  For distinct labels
$z_0,\ldots,z_q$, let
\[
 h_0,h_1,\ldots,h_q
\]
be those labels in this order and define the rate-oriented cycle
\begin{equation}
\label{eq:tau-star-q}
 \tau^\star(z_0,\ldots,z_q)=(h_0\,h_1\cdots h_q).
\end{equation}
Cycle notation is understood up to cyclic rotation.

For positive integers $r_1,\ldots,r_q$, let
\begin{equation}
\label{eq:Cq}
 \mathcal C_n(r_1,\ldots,r_q)
 =\sum_{\substack{(C_1,\ldots,C_q)\in\Cyc(\sigma_n)^q\\
                   C_1,\ldots,C_q\ \mathrm{distinct}}}
 \prod_{j=1}^q\one_{\{|C_j|=r_j\}}.
\end{equation}
This is an ordered distinct-cycle count, even when some $r_j$ coincide.

\begin{theorem}[Exact fixed-order multi-clock identity]
\label{thm:multiclock}
Fix $q\ge1$ and positive integers $r_1,\ldots,r_q$.  Put
\[
 R=r_1+\cdots+r_q.
\]
There is a nonnegative random sum $\mathcal I_{n;\mathbf r}^{(q)}$ with at
most $q!n$ summands such that, whenever $R<n$,
\begin{equation}
\label{eq:multiclock-identity}
 \left(\prod_{j=1}^q r_j\right)(n-R)
 \Ee\mathcal C_n(r_1,\ldots,r_q)
 =\Ee\mathcal I_{n;\mathbf r}^{(q)}.
\end{equation}
Moreover, for $\kappa>1$ and $u\ge0$,
\begin{equation}
\label{eq:multiclock-tail}
 \frac1n\Ee
 \sum_{\text{summands in }\mathcal I_{n;\mathbf r}^{(q)}}
 \one_{\{\log R_\tau>u\}}
 \le q!(q+1)e^{-\lambda_\kappa u},
\end{equation}
where $\lambda_\kappa=\kappa/(\kappa-1)$.  Consequently,
\begin{equation}
\label{eq:multiclock-first}
 \Ee\mathcal I_{n;\mathbf r}^{(q)}\le C_{\kappa,q}n.
\end{equation}
For $\kappa=1$, every factor is one and~\eqref{eq:multiclock-first}
holds as well.
\end{theorem}

\begin{proof}
Let $\pi\in S_q$.  For a source label $i$ with $L_n(i)>R$, put
\[
 s_{\pi,j}=\sum_{\ell=1}^j r_{\pi(\ell)},
 \qquad
 z_{\pi(j)}=\sigma_n^{s_{\pi,j}}(i),
 \qquad 1\le j\le q,
\]
and define
\begin{equation}
\label{eq:tau-pi}
 \tau_{i,\pi}=(i\,z_{\pi(q)}\,z_{\pi(q-1)}\cdots z_{\pi(1)}).
\end{equation}
Set
\begin{equation}
\label{eq:Iq}
 \mathcal I_{n;\mathbf r}^{(q)}
 =\sum_{i:L_n(i)>R}\ \sum_{\pi\in S_q}
 \one_{\{\tau^\star(i,z_1,\ldots,z_q)=\tau_{i,\pi}\}}
 R_{\tau_{i,\pi}}(X).
\end{equation}
There are at most $q!n$ summands.

For a target permutation, mark an ordered $q$-tuple of distinct cycles of
lengths $r_1,\ldots,r_q$, choose a marked label $z_j$ in the $j$th cycle,
and choose $i$ outside their union.  The number of such target marks is
\[
 (n-R)\left(\prod_{j=1}^q r_j\right)
 \mathcal C_n(r_1,\ldots,r_q).
\]
For each deterministic target mark, rotate
$\tau^\star(i,z_1,\ldots,z_q)$ so that it begins at $i$.  There is a unique
$\pi\in S_q$ for which
\[
 \tau^\star=(i\,z_{\pi(q)}\cdots z_{\pi(1)}).
\]
Right composition by $\tau^\star$ cuts a single source cycle whose marked
points occur in the order
\[
 i,z_{\pi(1)},\ldots,z_{\pi(q)}
\]
and whose successive segment lengths are
$r_{\pi(1)},\ldots,r_{\pi(q)}$ and the residual length.  Indeed,
$\tau^\star$ replaces the outgoing image of $i$ by the old outgoing image
of $z_{\pi(q)}$ and the outgoing image of $z_{\pi(j)}$ by that of
$z_{\pi(j-1)}$.  The resulting cycles are exactly the $q$ marked segments
and the residual segment.  Conversely, right composition by
$(\tau^\star)^{-1}$ merges those $q+1$ target cycles uniquely.  Thus the
marked transformation is bijective.  Summing~\eqref{eq:tau-cov-general}
over target marks and reorganizing by the source gives
\eqref{eq:multiclock-identity}.

For the tail bound, write the rate-oriented cycle as
$\tau=(h_0\,h_1\cdots h_q)$ with
\[
 \theta_{h_0}\ge\theta_{h_1}\ge\cdots\ge\theta_{h_q}.
\]
Then
\begin{align*}
 \log R_\tau
 &=\sum_{j=0}^q\theta_{h_j}(X_{h_j}-X_{h_{j+1}})\\
 &=(\theta_{h_0}-\theta_{h_q})X_{h_0}
   +\sum_{j=1}^q(\theta_{h_j}-\theta_{h_{j-1}})X_{h_j},
 \qquad h_{q+1}=h_0.
\end{align*}
Only the coefficient of $X_{h_0}$ is positive.  If it is zero, then
$R_\tau\le1$.  Otherwise,
\[
 \{\log R_\tau>u\}
 \subseteq
 \left\{X_{h_0}>\frac{u}{\theta_{h_0}-\theta_{h_q}}\right\}
 \subseteq
 \left\{X_{h_0}>\frac{u}{\theta_{h_0}-1}\right\},
\]
whose probability is at most $e^{-\lambda_\kappa u}$.

Partition the selected summands by $\pi\in S_q$ and by the position of
$h_0$ among $i,z_1,\ldots,z_q$.  Within one class,
$h_0=\sigma_n^t(i)$ for one fixed
$t\in\{0,s_{\pi,1},\ldots,s_{\pi,q}\}$.  Since $\sigma_n^t$ is a
permutation, its restriction to the selected source set is injective.
Reindexing by $h_0$ gives at most $ne^{-\lambda_\kappa u}$ per class,
and there are $q!(q+1)$ classes.  This proves
\eqref{eq:multiclock-tail}.

Finally, for each nonnegative factor $Z$,
\[
 Z\le1+\int_0^\infty e^u\one_{\{\log Z>u\}}\dd u.
\]
Use~\eqref{eq:multiclock-tail} and $\lambda_\kappa>1$ to obtain
\eqref{eq:multiclock-first}.
\end{proof}

\begin{corollary}[Fixed-order factorial domination]
\label{cor:factorial-domination}
For every fixed $q\ge1$, there is $C_{\kappa,q}<\infty$ such that
\begin{equation}
\label{eq:factorial-domination}
 \Ee\mathcal C_n(r_1,\ldots,r_q)
 \le\frac{C_{\kappa,q}}{r_1\cdots r_q}
\end{equation}
whenever $r_1+\cdots+r_q\le n/2$.
Consequently, if $f_1,\ldots,f_q$ are nonnegative functions supported on
$\{1,\ldots,W\}$ and $qW\le n/2$, then
\begin{equation}
\label{eq:factorial-functional}
 \Ee\!\sum_{\substack{(C_1,\ldots,C_q)\in\Cyc(\sigma_n)^q\\
                       C_1,\ldots,C_q\ \mathrm{distinct}}}
 \prod_{j=1}^q f_j(|C_j|)
 \le C_{\kappa,q}\prod_{j=1}^q
 \left(\sum_{r\le W}\frac{f_j(r)}r\right).
\end{equation}
\end{corollary}

\begin{proof}
Equation~\eqref{eq:factorial-domination} follows from
Theorem~\ref{thm:multiclock} and $n/(n-r_1-\cdots-r_q)\le2$.
Summing it against $\prod_jf_j(r_j)$ gives
\eqref{eq:factorial-functional}.
\end{proof}

\section{Second moments of the omitted-cycle and arithmetic remainders}
\label{sec:variance}

We now prove the variance estimate needed for the next checkpoint.  Recall
\[
 \Delta_n=B_n-B_n^\circ,
 \qquad
 G_n=B_n^\circ-\log O_n^\circ,
\]
and $|R_n|\le\Delta_n+G_n$.

\begin{lemma}[Second moment of the omitted-cycle term]
\label{lem:Delta-second}
One has
\begin{equation}
\label{eq:Delta-second}
 \Ee\Delta_n^2\le C_\kappa L^2(\log L)^2.
\end{equation}
\end{lemma}

\begin{proof}
Write
\[
 \Delta_n=\Delta_n^-+\Delta_n^++V_n,
\]
where the three sums range over $r\le b_n$,
$U_n<r\le n/4$, and $r>n/4$, respectively.  Deterministically,
$V_n\le4L$.

For a nonnegative weight $f$ supported on lengths at most $n/4$,
Corollary~\ref{cor:factorial-domination} with $q=2$, together with the
one-cycle bound $\Ee C_{n,r}\le C_\kappa/r$, gives
\begin{equation}
\label{eq:linear-second}
 \Ee\left(\sum_rf(r)C_{n,r}\right)^2
 \le C_\kappa\left(\sum_r\frac{f(r)}r\right)^2
   +C_\kappa\sum_r\frac{f(r)^2}r.
\end{equation}
For $f(r)=\log r\,\one_{\{r\le b_n\}}$, the right side is
$O((\log L)^4)$.  For
$f(r)=\log r\,\one_{\{U_n<r\le n/4\}}$, it is
$O(L^2(\log L)^2)$, because
\begin{align*}
 \sum_{U_n<r\le n/4}\frac{\log r}{r}&=O(L\log L),\\
 \sum_{U_n<r\le n/4}\frac{(\log r)^2}{r}&=O(L^2\log L).
\end{align*}
The inequality $(x+y+z)^2\le3(x^2+y^2+z^2)$ completes the proof.
\end{proof}

For the arithmetic term, let
\[
 \mathcal R_n=\{r:b_n<r\le U_n\},
 \qquad
 D_{n,m}=\sum_{\substack{r\in\mathcal R_n\\m\mid r}}C_{n,r}.
\]
Then
\begin{equation}
\label{eq:G-vonmangoldt}
 G_n=\sum_{m\le U_n}\Lambda(m)(D_{n,m}-1)_+,
\end{equation}
where $\Lambda$ is the von Mangoldt function.

\begin{lemma}[Prime-power least-common-multiple sums]
\label{lem:lcm-sums}
Let $y\ge2$ and let $\mathcal Q_y$ be the set of prime powers larger than
$y$.  Then
\begin{align}
 \sum_{m,m'\in\mathcal Q_y}
 \frac{\Lambda(m)\Lambda(m')}{\lcm(m,m')^2}
 &\le C\frac{\log y}{y},
 \label{eq:lcm-square-sum}\\
 \sum_{m,m'\in\mathcal Q_y}
 \frac{\Lambda(m)\Lambda(m')}{mm'\lcm(m,m')}
 &\le C\frac{\log y}{y^2}.
 \label{eq:lcm-cubic-sum}
\end{align}
\end{lemma}

\begin{proof}
The Chebyshev estimate $\sum_{k\le x}\Lambda(k)=O(x)$ and partial
summation give
\begin{equation}
\label{eq:Lambda-tail}
 \sum_{m>y}\frac{\Lambda(m)}{m^2}=O(1/y).
\end{equation}
If $m$ and $m'$ are powers of different primes, then
$\lcm(m,m')=mm'$, and their contribution to either sum is
$O(y^{-2})$ by~\eqref{eq:Lambda-tail}.

It remains to take $m=p^a$, $m'=p^b$.  By symmetry assume $a\le b$.
For~\eqref{eq:lcm-square-sum}, the same-prime contribution is at most
\[
 2\sum_p(\log p)^2
 \sum_{b:p^b>y}b p^{-2b}.
\]
The terms with $b=1$ satisfy
\[
 \sum_{p>y}\frac{(\log p)^2}{p^2}
 =O\left(\frac{\log y}{y}\right)
\]
by partial summation from $\sum_{p\le x}\log p=O(x)$.  For $b\ge2$, use
$p^{-2b}\le y^{-1}p^{-b}$ and
\[
 \sum_p\sum_{b\ge2}b(\log p)^2p^{-b}<\infty.
\]
This proves~\eqref{eq:lcm-square-sum}.

For~\eqref{eq:lcm-cubic-sum}, the same-prime contribution is at most
\begin{align*}
 2\sum_p(\log p)^2
 \sum_{b:p^b>y}p^{-2b}
 \sum_{\substack{a\le b\\p^a>y}}p^{-a}
 &\le\frac{C}{y}\sum_p(\log p)^2
 \sum_{b:p^b>y}p^{-2b}\\
 &\le C\frac{\log y}{y^2},
\end{align*}
using the estimate just proved.  This completes the proof.
\end{proof}

For $m\le U_n$, define
\begin{equation}
\label{eq:alpha-m}
 \alpha_m=\sum_{\substack{r\in\mathcal R_n\\m\mid r}}\frac1r.
\end{equation}
Then
\begin{equation}
\label{eq:alpha-bound}
 \alpha_m\le C\frac{\log(1+U_n/m)}m\le C\frac{L}{m}.
\end{equation}

\begin{lemma}[Second moment of the arithmetic overlap]
\label{lem:G-second}
One has
\begin{equation}
\label{eq:G-second}
 \Ee G_n^2\le C_\kappa L^2(\log L)^2.
\end{equation}
\end{lemma}

\begin{proof}
Put $y=L^2$ and split $G_n=G_n^{\le y}+G_n^{>y}$.

For the small prime powers, use
\[
 G_n^{\le y}
 \le A_n:=\sum_{m\le y}\Lambda(m)D_{n,m}
 =\sum_{\substack{C\in\Cyc(\sigma_n)\\|C|\in\mathcal R_n}}g_y(|C|),
\]
where only cycles with lengths in $\mathcal R_n$ are included and
\[
 g_y(r)=\sum_{\substack{m\le y\\m\mid r}}\Lambda(m)\le\log r\le L.
\]
By~\eqref{eq:linear-second},
\[
 \Ee A_n^2
 \le C_\kappa\left(\sum_{r\in\mathcal R_n}\frac{g_y(r)}r\right)^2
 +C_\kappa\sum_{r\in\mathcal R_n}\frac{g_y(r)^2}r.
\]
Now
\begin{align*}
 \sum_{r\in\mathcal R_n}\frac{g_y(r)}r
 &\le L\sum_{m\le y}\frac{\Lambda(m)}m
 \le C L\log y,\\
 \sum_{r\in\mathcal R_n}\frac{g_y(r)^2}r
 &\le L\sum_{r\in\mathcal R_n}\frac{g_y(r)}r
 \le C L^2\log y.
\end{align*}
Thus
\begin{equation}
\label{eq:G-small-second}
 \Ee(G_n^{\le y})^2\le C_\kappa L^2(\log L)^2.
\end{equation}

For the large prime powers,
\[
 (D-1)_+\le\frac12(D)_2,
\]
so
\begin{equation}
\label{eq:Hn}
 G_n^{>y}\le \mathcal H_n:=\frac12\sum_{m>y}\Lambda(m)(D_{n,m})_2.
\end{equation}
For prime powers $m,m'>y$, put $\ell=\lcm(m,m')$.  Expanding the two
ordered pairs of distinct cycles and classifying by whether their union
has four, three, or two cycles, Corollary~\ref{cor:factorial-domination}
with $q=4,3,2$ gives
\begin{equation}
\label{eq:D2D2}
 \Ee[(D_{n,m})_2(D_{n,m'})_2]
 \le C_\kappa\left(
 \alpha_m^2\alpha_{m'}^2
 +\alpha_\ell\alpha_m\alpha_{m'}
 +\alpha_\ell^2
 \right).
\end{equation}
Indeed, the three-cycle case has four possible cross-identifications and
the two-cycle case has two; these fixed multiplicities are absorbed into
$C_\kappa$.

Using~\eqref{eq:alpha-bound},~\eqref{eq:Lambda-tail}, and
Lemma~\ref{lem:lcm-sums}, we obtain
\begin{align*}
 \Ee\mathcal H_n^2
 &\le C_\kappa
 \left(\sum_{m>y}\Lambda(m)\alpha_m^2\right)^2\\
 &\quad+C_\kappa L^3
 \sum_{m,m'>y}
 \frac{\Lambda(m)\Lambda(m')}{mm'\lcm(m,m')}\\
 &\quad+C_\kappa L^2
 \sum_{m,m'>y}
 \frac{\Lambda(m)\Lambda(m')}{\lcm(m,m')^2}\\
 &\le C_\kappa\left(
 \frac{L^4}{y^2}
 +\frac{L^3\log y}{y^2}
 +\frac{L^2\log y}{y}
 \right)\\
 &\le C_\kappa(1+\log L).
\end{align*}
Together with~\eqref{eq:G-small-second} and
$(x+y)^2\le2x^2+2y^2$, this proves~\eqref{eq:G-second}.
\end{proof}

\begin{theorem}[Variance of the centered arithmetic remainder]
\label{thm:R-variance}
One has
\begin{equation}
\label{eq:R-variance}
 \Var(R_n)\le C_\kappa L^2(\log L)^2.
\end{equation}
\end{theorem}

\begin{proof}
By~\eqref{eq:R-sandwich},
$|R_n|\le\Delta_n+G_n$.  Hence
\[
 \Var(R_n)\le\Ee R_n^2
 \le2\Ee\Delta_n^2+2\Ee G_n^2.
\]
Apply Lemmas~\ref{lem:Delta-second} and~\ref{lem:G-second}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order-second-checkpoint}]
By Theorem~\ref{thm:R-variance},
\[
 \|R_n-\Ee R_n\|_2\le C_\kappa L\log L.
\]
Apply Criterion~\ref{crit:moment-rate} with $k=2$ and $d=1$ to obtain
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_\kappa\left[L^{-1/2}
 +L^{-1/3}(\log L)^{2/3}\right].
\]
The second term dominates.  The classical centering and scaling follow as
in Corollary~\ref{cor:classical}, because the resulting deterministic
shift-and-scale error is $O_\kappa(L^{-1/2}\log L)$.
\end{proof}

\section{All fixed moments of the arithmetic remainder}
\label{sec:all-moments}

Throughout this section, the moment order $k$ is fixed as $n\to\infty$;
constants may depend on $k$.  In particular, for all sufficiently large
$n$, the support conditions $kb_n\le n/2$ and $2kU_n\le n/2$ hold.

\subsection{Set-partition bounds for linear cycle statistics}

Let $\mathfrak P_k$ denote the set of set partitions of
$\{1,\ldots,k\}$.

\begin{lemma}[Set-partition moment bound]
\label{lem:set-partition-moment}
Let $f$ be a nonnegative function supported on $\{1,\ldots,W\}$, where
$kW\le n/2$, and put
\[
 S_f=\sum_{C\in\Cyc(\sigma_n)}f(|C|),
 \qquad
 A_j(f)=\sum_{r\le W}\frac{f(r)^j}{r}.
\]
Then
\begin{equation}
\label{eq:set-partition-moment}
 \Ee S_f^k
 \le C_{\kappa,k}
 \sum_{\pi\in\mathfrak P_k}
 \prod_{B\in\pi}A_{|B|}(f).
\end{equation}
\end{lemma}

\begin{proof}
Expand $S_f^k$ as a sum over ordered $k$-tuples of cycles and partition the
slots according to which slots contain the same cycle.  For a fixed
$\pi\in\mathfrak P_k$, order its blocks by their least elements.  The
corresponding term is a sum over $|\pi|$ distinct cycles, with the weight
$f^{|B|}$ attached to the cycle indexed by the block $B$.  Since
$|\pi|W\le kW\le n/2$, Corollary~\ref{cor:factorial-domination} bounds that
term by the corresponding product in~\eqref{eq:set-partition-moment}.
Summing over $\pi$ proves the result.
\end{proof}

\subsection{All moments of the omitted-cycle term}

\begin{lemma}[All fixed moments of the omitted-cycle term]
\label{lem:Delta-all-moments}
For every fixed integer $k\ge1$,
\begin{equation}
\label{eq:Delta-all-moments}
 \Ee\Delta_n^k\le C_{\kappa,k}L^k(\log L)^k.
\end{equation}
\end{lemma}

\begin{proof}
Put $W_{n,k}=\lfloor n/(2k)\rfloor$ and write
\[
 \Delta_n=\Delta_{n,k}^-+\Delta_{n,k}^++V_{n,k},
\]
where the three sums range over $r\le b_n$,
$U_n<r\le W_{n,k}$, and $r>W_{n,k}$, respectively.  Fewer than $2k$
cycles can have length larger than $W_{n,k}$, so
\begin{equation}
\label{eq:Vnk-bound}
 V_{n,k}\le2kL.
\end{equation}

For $j\ge1$, integral comparison gives
\begin{align}
 \sum_{r\le b_n}\frac{(\log r)^j}{r}
 &\le C_j(\log L)^{j+1},
 \label{eq:small-omitted-sum}\\
 \sum_{U_n<r\le W_{n,k}}\frac{(\log r)^j}{r}
 &\le C_{j,k}L^j\log L.
 \label{eq:upper-omitted-sum}
\end{align}
For the second estimate, use
$\log U_n=L-A_0\log L+O(1)$ and
$\log W_{n,k}=L+O_k(1)$.

Apply Lemma~\ref{lem:set-partition-moment} first to
$f(r)=\log r\,\one_{\{r\le b_n\}}$.  A partition $\pi$ contributes at most
\[
 C_{\kappa,k}(\log L)^{\sum_{B\in\pi}(|B|+1)}
 =C_{\kappa,k}(\log L)^{k+|\pi|},
\]
so
\[
 \Ee(\Delta_{n,k}^-)^k\le C_{\kappa,k}(\log L)^{2k}.
\]
Applying the same lemma to
$f(r)=\log r\,\one_{\{U_n<r\le W_{n,k}\}}$, a partition $\pi$ contributes
at most
\[
 C_{\kappa,k}L^k(\log L)^{|\pi|},
\]
and hence
\[
 \Ee(\Delta_{n,k}^+)^k
 \le C_{\kappa,k}L^k(\log L)^k.
\]
Combine these estimates with~\eqref{eq:Vnk-bound} and
$(x+y+z)^k\le3^{k-1}(x^k+y^k+z^k)$.
\end{proof}

\subsection{Small prime powers}

Put $y=L^2$ and split
\[
 G_n=G_n^{\le y}+G_n^{>y}
\]
according to whether the prime power in~\eqref{eq:G-vonmangoldt} is at most
or larger than $y$.

\begin{lemma}[All fixed moments of the small-prime-power overlap]
\label{lem:G-small-all-moments}
For every fixed integer $k\ge1$,
\begin{equation}
\label{eq:G-small-all-moments}
 \Ee(G_n^{\le y})^k
 \le C_{\kappa,k}L^k(\log L)^k.
\end{equation}
\end{lemma}

\begin{proof}
As in the second-moment proof,
\[
 G_n^{\le y}
 \le A_{n,y}:=
 \sum_{\substack{C\in\Cyc(\sigma_n)\\|C|\in\mathcal R_n}}g_y(|C|),
 \qquad
 g_y(r)=\sum_{\substack{m\le y\\m\mid r}}\Lambda(m).
\]
The identity $\sum_{m\mid r}\Lambda(m)=\log r$ gives
$0\le g_y(r)\le\log r\le L$.  Define
\[
 M_j(y)=\sum_{r\in\mathcal R_n}\frac{g_y(r)^j}{r}.
\]
Using~\eqref{eq:alpha-bound} and the Chebyshev estimate,
\[
 M_1(y)
 =\sum_{m\le y}\Lambda(m)\alpha_m
 \le CL\sum_{m\le y}\frac{\Lambda(m)}m
 \le CL\log y.
\]
Therefore, for every $j\ge1$,
\begin{equation}
\label{eq:Mj-bound}
 M_j(y)\le L^{j-1}M_1(y)\le C L^j\log L.
\end{equation}
For fixed $k$, the statistic $A_{n,y}$ is supported on lengths at most
$U_n$, and $kU_n\le n/2$ for all sufficiently large $n$.  Apply
Lemma~\ref{lem:set-partition-moment}.  By~\eqref{eq:Mj-bound}, a partition
$\pi$ contributes at most
$C_{\kappa,k}L^k(\log L)^{|\pi|}$, which proves
\eqref{eq:G-small-all-moments}.
\end{proof}

\subsection{Prime-class graph sums}

\begin{lemma}[One-prime graph sum]
\label{lem:one-prime-graph}
Let $H=(V,E)$ be a fixed loopless multigraph with no isolated vertices,
$s=|E|\ge1$, and $q=|V|\ge2$.  For $y\ge2$, put
\[
 \mathcal Q_H(y)
 =\sum_{\mathfrak p}(\log\mathfrak p)^s
 \sum_{\substack{(a_e)_{e\in E}\in\mathbb N^E\\
                   \mathfrak p^{a_e}>y\ \text{for all }e}}
 \mathfrak p^{-\sum_{x\in V}\max_{e\ni x}a_e},
\]
where $\mathfrak p$ ranges over primes.  Then
\begin{equation}
\label{eq:one-prime-graph}
 \mathcal Q_H(y)
 \le C_H\frac{(\log y)^{s-1}}{y^{q-1}}.
\end{equation}
\end{lemma}

\begin{proof}
For a prime $\mathfrak p$, let
\[
 h_{\mathfrak p}=\min\{a\ge1:\mathfrak p^a>y\}.
\]
If
$j=\max_{e\in E}(a_e-h_{\mathfrak p})$, then every vertex contributes the
baseline $h_{\mathfrak p}$, and the two endpoints of an edge attaining the
maximum each contribute an additional $j$.  Hence
\[
 \sum_{x\in V}\max_{e\ni x}a_e
 \ge qh_{\mathfrak p}+2j.
\]
There are at most $(j+1)^s$ exponent vectors with this value of the maximum.
Consequently,
\begin{equation}
\label{eq:fixed-prime-graph}
 \sum_{\substack{(a_e)_{e\in E}\in\mathbb N^E\\
                   \mathfrak p^{a_e}>y\ \text{for all }e}}
 \mathfrak p^{-\sum_x\max_{e\ni x}a_e}
 \le C_s\mathfrak p^{-qh_{\mathfrak p}}.
\end{equation}

If $\mathfrak p>y$, then $h_{\mathfrak p}=1$, and partial summation from
$\sum_{\mathfrak p\le x}\log\mathfrak p=O(x)$ gives
\[
 \sum_{\mathfrak p>y}\frac{(\log\mathfrak p)^s}{\mathfrak p^q}
 \le C_{s,q}\frac{(\log y)^{s-1}}{y^{q-1}}.
\]
If $\mathfrak p\le y$, then
\[
 \mathfrak p^{-qh_{\mathfrak p}}
 \le y^{-(q-1)}\mathfrak p^{-h_{\mathfrak p}}
\]
and $\mathfrak p^{-h_{\mathfrak p}}<y^{-1}$.  Thus
\[
 \sum_{\mathfrak p\le y}(\log\mathfrak p)^s
 \mathfrak p^{-qh_{\mathfrak p}}
 \le \frac{(\log y)^{s-1}}{y^q}
 \sum_{\mathfrak p\le y}\log\mathfrak p
 \le C\frac{(\log y)^{s-1}}{y^{q-1}}.
\]
Combine these bounds with~\eqref{eq:fixed-prime-graph}.
\end{proof}

\subsection{All moments of the large-prime-power overlap}

\begin{lemma}[All fixed moments of the large-prime-power overlap]
\label{lem:G-large-all-moments}
For every fixed integer $k\ge1$,
\begin{equation}
\label{eq:G-large-all-moments}
 \Ee(G_n^{>y})^k
 \le C_{\kappa,k}(1+\log L)^{k-1}.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:Hn},
\[
 G_n^{>y}\le\mathcal H_n
 =\frac12\sum_{y<m\le U_n}\Lambda(m)(D_{n,m})_2.
\]
Expand $\mathcal H_n^k$.  Each factor $(D_{n,m_e})_2$ contributes an
ordered pair of distinct cycle slots.  An identification pattern among the $2k$ slots determines a loopless
multigraph $\Gamma$ with $k$ labeled edges and $v$ nonisolated vertices,
where $2\le v\le2k$.  Endpoint order contributes only a finite
$k$-dependent multiplicity, so there are finitely many relevant patterns for
fixed $k$.

For a vertex $x\in V(\Gamma)$, put
\[
 \ell_x=\lcm\{m_e:e\ni x\},
\]
and extend $\alpha_m$ by zero for $m>U_n$.  Applying
Corollary~\ref{cor:factorial-domination} to the distinct cycles represented
by the vertices gives
\begin{equation}
\label{eq:identification-graph-bound}
 \Ee\prod_{e=1}^k(D_{n,m_e})_2
 \le C_{\kappa,k}
 \sum_{\Gamma}\prod_{x\in V(\Gamma)}\alpha_{\ell_x}
 \le C_{\kappa,k}
 \sum_{\Gamma}L^v\prod_{x\in V(\Gamma)}\ell_x^{-1}.
\end{equation}
Here $vU_n\le2kU_n\le n/2$ for all sufficiently large $n$.

Fix one identification graph $\Gamma$ and partition its edge set according
to the base primes of the prime powers $m_e$.  Let the resulting nonempty
classes be $B_1,\ldots,B_c$.  For class $B_i$, let $H_i$ be the loopless
subgraph consisting of those edges and their incident vertices, and put
\[
 s_i=|B_i|,
 \qquad
 q_i=|V(H_i)|.
\]
Distinct prime bases factor multiplicatively in $\prod_x\ell_x$.  On that
factorized sum, drop both the upper bounds $m_e\le U_n$ and the requirement
that the primes assigned to different classes be distinct.  Applying
Lemma~\ref{lem:one-prime-graph} to each class then gives
\begin{equation}
\label{eq:prime-class-product}
 \sum_{\substack{m_1,\ldots,m_k>y\\
                   \text{with the fixed base-prime partition}}}
 \frac{\prod_{e=1}^k\Lambda(m_e)}
      {\prod_{x\in V(\Gamma)}\ell_x}
 \le C_k\prod_{i=1}^c
 \frac{(\log y)^{s_i-1}}{y^{q_i-1}}
 =C_k\frac{(\log y)^{k-c}}{y^S},
\end{equation}
where
\[
 S=\sum_{i=1}^c(q_i-1).
\]
Every class contains an edge, so $q_i\ge2$ and hence $S\ge c$.  Every
vertex of $\Gamma$ occurs in at least one class, so
$\sum_iq_i\ge v$ and $S\ge v-c$.  Therefore
\[
 S\ge\max\{c,v-c\}\ge\frac v2.
\]
Since $y=L^2$,
\[
 L^vy^{-S}=L^{v-2S}\le1.
\]
Equations~\eqref{eq:identification-graph-bound} and
\eqref{eq:prime-class-product}, followed by summation over the finitely many
identification patterns and edge partitions, yield
\[
 \Ee\mathcal H_n^k
 \le C_{\kappa,k}(1+\log L)^{k-1}.
\]
This proves~\eqref{eq:G-large-all-moments}.
\end{proof}

\subsection{Completion of the fixed-moment hierarchy}

\begin{proof}[Proof of Theorem~\ref{thm:R-all-moments}]
By Lemmas~\ref{lem:G-small-all-moments} and
\ref{lem:G-large-all-moments},
\[
 \Ee G_n^k\le C_{\kappa,k}L^k(\log L)^k.
\]
Together with Lemma~\ref{lem:Delta-all-moments} and the deterministic bound
$|R_n|\le\Delta_n+G_n$, this gives
\[
 \Ee|R_n|^k\le C_{\kappa,k}L^k(\log L)^k.
\]
Finally,
\[
 \|R_n-\Ee R_n\|_k
 \le\|R_n\|_k+|\Ee R_n|
 \le2\|R_n\|_k,
\]
which proves the centered estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order-fixed-moments}]
Apply Criterion~\ref{crit:moment-rate} with $d=1$ and the moment order $k$.
For the classical centering and scale, use
\[
 |m_n-\tfrac12L^2|\le C_\kappa L\log L,
 \qquad
 \frac{\sqrt{v_n}}{\sqrt{L^3/3}}
 =1+O\!\left(\frac{\log L}{L}\right).
\]
The resulting normal shift-and-scale error is
\[
 O_\kappa(L^{-1/2}\log L).
\]
For every fixed $k$, this is
\[
 o\!\left(
 L^{-k/(2(k+1))}(\log L)^{k/(k+1)}
 \right).
\]
\end{proof}

\begin{corollary}[Third-moment checkpoint]
\label{cor:third-moment-checkpoint}
One has
\[
 \Kol\!\left(
 \frac{\log O_n-m_n}{\sqrt{v_n}},N(0,1)\right)
 \le C_\kappa L^{-3/8}(\log L)^{3/4},
\]
and the same rate holds with the classical centering and scale.
\end{corollary}

\begin{proof}
Take $k=3$ in Theorem~\ref{thm:order-fixed-moments}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:order-almost-sharp}]
Fix $\varepsilon>0$ and choose an integer $k$ so large that
$1/(2(k+1))<\varepsilon/2$.  Then
\[
 L^{-k/(2(k+1))}(\log L)^{k/(k+1)}
 =L^{-1/2+1/(2(k+1))}(\log L)^{k/(k+1)}
 \le L^{-1/2+\varepsilon}
\]
for all sufficiently large $n$.  Apply
Theorem~\ref{thm:order-fixed-moments}; its classical-centering statement
gives the second assertion.
\end{proof}

\part{Sharp rate and first Edgeworth expansion}

\section{Audit gate I: free-depth endpoint input and polynomial switching}
\label{sec:free-depth-gate}

The polynomial approximation requires a stronger specialization of the
finite-endpoint construction than the square-root reset used in
Theorem~\ref{thm:proxy}.  The source theorem is formulated with a free
terminal depth.  We record the precise quantitative consequence used here.

For a window $r_-\le r\le r_+$ and a fixed number $q$ of independent roots,
put
\[
 K=qr_+,
 \qquad
 \delta=K/n,
 \qquad
 h=\delta^{1/4},
 \qquad
 \rho=\delta^{1/(4\kappa)},
 \qquad
 M=\sqrt{nK}.
\]

\begin{inputtheorem}[Free-depth finite-endpoint comparison]
\label{input:free-depth}
Let $m$ satisfy
\[
 1\le m\le r_-/3
\]
and
\[
 m\to\infty,
 \quad mh\to0,
 \quad m\rho\to0,
 \quad m^2/M\to0,
 \quad mL/M\to0,
 \quad m/(hM)\to0.
\]
For every fixed $q$, the conditional endpoint comparison of
\cite{LongSwitch2026} has error at most
\begin{align}
 \mathcal E_{n,q}(m)\le C_{\kappa,q}\bigg[&
 (1-\alpha)^{m-1}+mh+\frac{m^2}{M}+m\rho+\frac{mL}{M}
 +\rho+\delta+\delta^{1/2}\log(1/\delta)
 \notag\\
 &+h^{-1}\log(1/\delta)e^{-cM}
 +n^2h^{-1}e^{-chM}+n^{-2}\bigg].
 \label{eq:free-depth-input-error}
\end{align}
The global bound is the mean conditional total-variation comparison relative
to the coarse environment in the source theorem; it is not a fully quenched
arbitrary-deletion statement. The compatible terminal-history comparisons
are used only within that theorem's stopped exploration and averaging.
Its annealed observable consequence also applies to products of bounded
Lipschitz functions of the selected swap factors: if $F_A(i,j)=R_{ij}\wedge A$, then the one-root error
is at most $C_\kappa A\mathcal E_{n,1}(m)$ and the two-root error is at most
$C_\kappa A^2\mathcal E_{n,2}(m)$.

For every fixed $q,Q$, on a window
\[
 L^3\le r_-\le r_+\le n/L^A,
\]
the choice $m=\lfloor\log(1/\delta)\rfloor$ is admissible and, after choosing
$A=A(\kappa,q,Q)$ sufficiently large,
\[
 \mathcal E_{n,q}(m)\le C_{\kappa,q,Q}L^{-Q}.
\]
\end{inputtheorem}

\begin{proof}[Verification of the polynomial specialization]
The complete proof of the free-depth theorem is in
\cite{LongSwitch2026}; here we verify the specialization and the observable
constants used below.  On the stated window,
$m\le L+O_q(1)\ll r_-$, while
\[
 M\ge c_q\sqrt n\,L^{3/2},
 \qquad
 hM=n\delta^{3/4}\ge c_qn^{1/4}L^{9/4}.
\]
Hence every admissibility ratio tends to zero uniformly.  Moreover,
\[
 (1-\alpha)^m\le C\delta^c,
 \qquad
 mh\le C(1+\log(1/\delta))\delta^{1/4},
 \qquad
 m\rho\le C(1+\log(1/\delta))\delta^{1/(4\kappa)}.
\]
The inverse-row terms are $O(L^{1/2}n^{-1/2})$, and the environment terms
are smaller than every fixed power of $L^{-1}$.  Since
$\delta\le qL^{-A}$, increasing $A$ makes
\eqref{eq:free-depth-input-error} $O(L^{-Q})$.

For a bounded function of one exact swap factor, replacing an exact clock by
its block representative changes $\log R_{ij}$ by $O_\kappa(h)$; the map
$z\mapsto e^z\wedge A$ is bounded and $A$-Lipschitz.  Thus the
coarse-to-exact replacement costs $O_\kappa(Ah)$, already present in
$\mathcal E_{n,1}$.  Conditional total variation contributes
$O(A\mathcal E_{n,1})$.  A telescoping product gives the corresponding
$O(A^2\mathcal E_{n,2})$ two-root bound.  This proves the stated observable
form, now recorded explicitly in the switching manuscript as
Corollary~\texttt{cor:quantitative-truncation-interface}.
\end{proof}

For a dyadic block $a\le r<2a$, define
\[
 X_{n,r}^{(A)}=\frac1n\sum_{i:L_n(i)>r}F_A(i,\sigma_n^r(i)),
 \qquad
 D_{n,A}=\frac1{n^2}\sum_{i,j=1}^nF_A(i,j),
 \qquad
 \mu_{n,A}=\Ee D_{n,A}.
\]

\begin{proposition}[Polynomial one-block switching]
\label{prop:poly-block}
For every fixed $Q>0$, after choosing $A_0$ sufficiently large,
\[
 \sup_{b_n\le a\le U_n}\ \sup_{a\le r<2a}
 \Ee\left|\frac{S_{n,r}}n-1\right|
 \le C_{\kappa,Q}L^{-Q-2}.
\]
Consequently,
\begin{equation}
\label{eq:poly-unweighted-dyadic}
 \sum_{j:a_j\le U_n}
 \sup_{a_j\le r<2a_j}
 \Ee\left|\frac{S_{n,r}}n-1\right|
 \le C_{\kappa,Q}L^{-Q},
 \qquad a_j=2^jb_n.
\end{equation}
\end{proposition}

\begin{proof}
Apply Input Theorem~\ref{input:free-depth} on $[a,2a]$, first with one root
and then with two independent roots.  For any prescribed $M_0>0$, increasing
$A_0$ gives
\begin{align}
 |\Ee X_{n,r}^{(A)}-\mu_{n,A}|&\le C_\kappa A L^{-M_0},
 \label{eq:poly-first-A}\\
 |\Ee(X_{n,r}^{(A)})^2-\Ee D_{n,A}^2|&\le C_\kappa A^2L^{-M_0}.
 \label{eq:poly-second-A}
\end{align}
Replacing one clock changes at most $2n$ summands of $D_{n,A}$, each by at
most $A$, so Efron--Stein gives
\[
 \Var(D_{n,A})\le4A^2/n.
\]
Equations~\eqref{eq:poly-first-A} and~\eqref{eq:poly-second-A} therefore
imply
\[
 \Ee|X_{n,r}^{(A)}-\mu_{n,A}|^2
 \le C_\kappa A^2(L^{-M_0}+n^{-1}).
\]
The selected-pair and fresh-pair tail estimates from the switching
manuscript give, for $\kappa>1$,
\[
 \Ee\frac{S_{n,r}-S_{n,r}^{(A)}}n+|1-\mu_{n,A}|
 \le C_\kappa A^{-1/(\kappa-1)}.
\]
Choose $A=L^{(\kappa-1)(Q+4)}$ and then choose $M_0$ so large that the
truncated $L^2$ term is $O(L^{-Q-4})$.  This proves the asserted one-block
bound.  When $\kappa=1$, all swap factors equal one and the same conclusion
follows with $A=1$.  There are $O(L)$ dyadic blocks, which proves
\eqref{eq:poly-unweighted-dyadic}.
\end{proof}

\section{Audit gate II: polynomial passive-mark product--Poisson approximation}
\label{sec:poly-pp}

Let
\[
 \mathcal I_n=\{r\in\mathbb Z:b_n<r\le U_n\},
 \qquad
 \xi_n=(C_{n,r})_{r\in\mathcal I_n}.
\]
A permutation-measurable random element $M_n=M_n(\sigma_n)$ is called a
\emph{passive mark} if every good split with $r\in\mathcal I_n$ and
source-cycle length greater than $r+U_n$ leaves $M_n$ unchanged.  More
general clock-dependent marks would require the marked switching identity to
be formulated on the full clock space; no such extension is used here.

\begin{lemma}[Passive-mark Campbell--Poisson transfer]
\label{lem:passive-Stein}
Let $I$ be finite, let $\mathsf M$ be a standard Borel space, let $(X,M)$
take values in $\mathbb Z_+^I\times\mathsf M$, and let $\lambda_i\ge0$.
Suppose that for every measurable family
$g_i:\mathbb Z_+^I\times\mathsf M\to[-1,1]$,
\[
 \left|
 \Ee\sum_{i\in I}X_i g_i(X-e_i,M)
 -\sum_{i\in I}\lambda_i\Ee g_i(X,M)
 \right|\le\varepsilon.
\]
If $Z_i$ are independent $\Pois(\lambda_i)$ variables and $\widetilde M$ is
an independent copy of $M$, independent of $Z$, then
\[
 \TV\bigl(\cL(X,M),\cL(Z,\widetilde M)\bigr)\le\varepsilon.
\]
The constant is independent of $|I|$ and $\sum_i\lambda_i$.
\end{lemma}

\begin{proof}
Let $A\subseteq\mathbb Z_+^I\times\mathsf M$ be measurable and, for
$m\in\mathsf M$, put $f_m(x)=\one_A(x,m)$.  Let $\mathcal A$ be the
immigration--death generator with immigration rates $(\lambda_i)_{i\in I}$,
and let $P_t$ be its semigroup.  With $\pi$ denoting the product--Poisson
law, define
\[
 h_A(x,m)=-\int_0^\infty\{P_tf_m(x)-\pi f_m\}\dd t.
\]
Coupling the chain started from $x$ to a stationary chain bounds the
integrand by
$\min\{1,e^{-t}(|x|+\sum_i\lambda_i)\}$, so the integral is finite.
Because the first coordinate is countable and $\mathsf M$ is standard
Borel, this is jointly measurable.  The usual coupling of chains started
from $x$ and $x+e_i$ shows that
\[
 g_i(x,m):=h_A(x+e_i,m)-h_A(x,m)
 \quad\text{satisfies}\quad |g_i(x,m)|\le1
\]
uniformly in $x,m,i$.  The Stein equation gives
\[
 \mathcal A h_A(x,m)=f_m(x)-\pi f_m.
\]
Consequently,
\begin{align*}
 &\Pp\{(X,M)\in A\}
 -\Pp\{(Z,\widetilde M)\in A\}\\
 &\quad=\Ee\mathcal A h_A(X,M)\\
 &\quad=\sum_{i\in I}\lambda_i\Ee g_i(X,M)
 -\Ee\sum_{i\in I}X_i g_i(X-e_i,M).
\end{align*}
The assumed Campbell discrepancy bounds the absolute value by
$\varepsilon$.  Taking the supremum over $A$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly-pp}]
Let $M_n=M_n(\sigma_n)$ be a permutation-measurable passive mark and let
$g_r:\mathbb Z_+^{\mathcal I_n}\times\mathsf M\to[-1,1]$.  Apply the marked
one-switch identity with
\[
 \Phi_r(\pi)=
 \begin{cases}
 g_r(\xi(\pi)-e_r,M(\pi)),&C_r(\pi)\ge1,\\
 0,&C_r(\pi)=0.
 \end{cases}
\]
On a good split, the core vector increases by $e_r$ and the mark is
unchanged.  On the exceptional source-cycle range the two test functions
have modulus at most one.  Exactly as in the unmarked Campbell calculation,
\begin{align*}
 &\left|
 \Ee\sum_{r\in\mathcal I_n}C_{n,r}g_r(\xi_n-e_r,M_n)
 -\sum_{r\in\mathcal I_n}a_{n,r}\Ee g_r(\xi_n,M_n)
 \right|\\
 &\qquad\le
 C\sum_j\sup_{a_j\le r<2a_j}
 \Ee\left|\frac{S_{n,r}}n-1\right|
 +C_\kappa L\left(\frac{U_n}{n}\right)^\beta.
\end{align*}
The first term is $O(L^{-Q})$ by
Proposition~\ref{prop:poly-block}; the second is $L^{1-A_0\beta}$ and is
made $O(L^{-Q})$ by increasing $A_0$.  Lemma~\ref{lem:passive-Stein} proves
the joint product--Poisson estimate.

Taking a constant mark proves the unmarked assertion.  For
$K_n^+=\sum_{r>U_n}C_{n,r}$, a good split replaces one upper cycle by one
upper residual cycle, so the mark is passive.
\end{proof}

\begin{corollary}[Polynomial lower tail for the number of core cycles]
\label{cor:core-lower-tail}
Let
\[
 K_n^\circ=\sum_{b_n<r\le U_n}C_{n,r}.
\]
Then
\[
 \Pp\{K_n^\circ\le4\}\le C_\kappa L^{-3}.
\]
\end{corollary}

\begin{proof}
Under the comparison law, the sum of the core coordinates is Poisson with
mean
\[
 \lambda_n=\sum_{b_n<r\le U_n}a_{n,r}
 =L-(A_0+3)\log L+O(1)\ge L/2
\]
for all large $n$.  Its lower tail at four is $O(L^4e^{-L/2})$.  Apply
Theorem~\ref{thm:poly-pp} with $Q=4$ and use contraction of total variation
under summation.
\end{proof}

\section{Audit gate III: the independent linearized Poisson Edgeworth theorem}
\label{sec:poisson-edgeworth}

For all sufficiently large $n$, put
\[
 y=y_n=\left\lfloor L^{9/10}(\log L)^{1/5}\right\rfloor,\qquad
 V_L=L^{6/5}(\log L)^{3/5},\qquad
 e_L=L^{-3/5}(\log L)^{1/5}.
\]
For an integer $r\ge1$, define
\[
 g_y(r)=\sum_{\substack{m\le y\\m\mid r}}\Lambda(m),
 \qquad
 q_y(r)=\log r-g_y(r).
\]
The identity $\sum_{m\mid r}\Lambda(m)=\log r$ gives
$0\le q_y(r)\le\log r$.

Let $(N_{n,r})_{r\in\mathcal I_n}$ be independent with
$N_{n,r}\sim\Pois(a_{n,r})$, and define
\[
 Y_n=\sum_{r\in\mathcal I_n}q_y(r)N_{n,r},
 \quad
 \mu_{q,n}=\sum_{r\in\mathcal I_n}a_{n,r}q_y(r),
 \quad
 \sigma_{q,n}^2=\sum_{r\in\mathcal I_n}a_{n,r}q_y(r)^2.
\]
Also put
\[
 \rho_{3,q,n}=\sum_{r\in\mathcal I_n}a_{n,r}q_y(r)^3,
 \qquad
 \gamma_{q,n}=\rho_{3,q,n}/\sigma_{q,n}^3.
\]

\begin{lemma}[Linearized cumulants]
\label{lem:linearized-cumulants}
One has
\begin{align}
 \sigma_{q,n}^2&=\frac13L^3+O(L^2\log L),
 \label{eq:q-variance}\\
 \rho_{3,q,n}&=\frac14L^4+O(L^3\log L),
 \label{eq:q-third}\\
 \sum_{r\in\mathcal I_n}a_{n,r}q_y(r)^4&=O(L^5).
 \label{eq:q-fourth}
\end{align}
Consequently,
\begin{equation}
\label{eq:q-skewness}
 \gamma_{q,n}=\frac{3\sqrt3}{4}L^{-1/2}
 +O\!\left(\frac{\log L}{L^{3/2}}\right).
\end{equation}
\end{lemma}

\begin{proof}
For fixed $k\ge0$, the same integral comparison as in
Lemma~\ref{lem:rho} gives
\[
 \sum_{r\in\mathcal I_n}a_{n,r}(\log r)^k
 =\frac{L^{k+1}}{k+1}+O_k(L^k\log L).
\]
For $j\ge0$,
\begin{align*}
 \sum_{r\in\mathcal I_n}a_{n,r}(\log r)^jg_y(r)
 &=\sum_{m\le y}\Lambda(m)
   \sum_{\substack{r\in\mathcal I_n\\m\mid r}}
   a_{n,r}(\log r)^j\\
 &\le C_jL^{j+1}\sum_{m\le y}\frac{\Lambda(m)}m
 \le C_jL^{j+1}\log y.
\end{align*}
Since
\[
 0\le(\log r)^k-q_y(r)^k
 \le k(\log r)^{k-1}g_y(r),
\]
the assertions for $k=2,3$ follow.  The fourth moment follows from
$q_y(r)\le\log r$.  Dividing~\eqref{eq:q-third} by the three-halves power
of~\eqref{eq:q-variance} proves~\eqref{eq:q-skewness}.
\end{proof}

Let
\[
 X_n=\frac{Y_n-\mu_{q,n}}{\sigma_{q,n}},
 \qquad
 \phi_n(t)=\Ee e^{itX_n}.
\]

\begin{lemma}[Low-frequency Edgeworth expansion]
\label{lem:edgeworth-low}
There are $c,C>0$ such that, for $|t|\le c\sqrt L$,
\[
 |\phi_n(t)|\le e^{-ct^2}.
\]
If
\[
 \widehat G_n(t)=e^{-t^2/2}\left(1+\frac{(it)^3}{6}\gamma_{q,n}\right),
\]
then
\[
 \int_{|t|\le c\sqrt L}
 \frac{|\phi_n(t)-\widehat G_n(t)|}{|t|}\dd t
 \le \frac CL.
\]
\end{lemma}

\begin{proof}
The compound-Poisson exponent is
\[
 \log\phi_n(t)=\sum_{r\in\mathcal I_n}a_{n,r}
 \left(e^{itq_y(r)/\sigma_{q,n}}-1-\frac{itq_y(r)}{\sigma_{q,n}}\right).
\]
Since $\max_rq_y(r)/\sigma_{q,n}=O(L^{-1/2})$, Taylor expansion on
$|t|\le c\sqrt L$ gives
\[
 \log\phi_n(t)=-\frac12t^2+\frac{(it)^3}{6}\gamma_{q,n}+R_n(t),
 \qquad |R_n(t)|\le Ct^4/L.
\]
The cosine bound gives the Gaussian modulus estimate.  On
$|t|\le L^{1/12}$, exponentiation yields
\[
 |\phi_n(t)-\widehat G_n(t)|
 \le \frac C L(t^4+t^6)e^{-ct^2}.
\]
On $L^{1/12}<|t|\le c\sqrt L$, both terms have exponentially small
modulus.  Integration proves the claim.
\end{proof}

\begin{lemma}[Uniform logarithmic Riemann sum]
\label{lem:log-Riemann-edgeworth}
Let
\[
 \lambda_n=\sum_{r\in\mathcal I_n}a_{n,r},
 \qquad
 M_n(u)=\frac1{\lambda_n}\sum_{r\in\mathcal I_n}
 a_{n,r}e^{iuq_y(r)/L}.
\]
Uniformly for $|u|\le\sqrt L/(\log L)^2$,
\begin{equation}
\label{eq:log-Riemann-edgeworth}
 M_n(u)=\int_0^1e^{iux}\dd x
 +O\!\left(\frac{\log L}{L}+\frac{|u|\log y}{L}\right).
\end{equation}
\end{lemma}

\begin{proof}
Replacing $q_y(r)$ by $\log r$ costs at most
\[
 \frac{|u|}{L\lambda_n}\sum_{r\in\mathcal I_n}a_{n,r}g_y(r)
 \le C\frac{|u|\log y}{L}.
\]
Replacing $a_{n,r}$ by $1/r$ costs $O(U_n/(nL))$.  Uniformly on the stated
range, the derivative of
$x^{-1}e^{iu\log x/L}$ is $O(x^{-2})$, so sum--integral comparison gives
\[
 \sum_{b_n<r\le U_n}\frac1r e^{iu\log r/L}
 =L\int_{\log b_n/L}^{\log U_n/L}e^{iuv}\dd v+O(b_n^{-1}).
\]
Now
$\lambda_n=L-(A_0+3)\log L+O(1)$, while the two omitted endpoint intervals
in $[0,1]$ have total length $O(\log L/L)$.  Division by $\lambda_n$ proves
\eqref{eq:log-Riemann-edgeworth}.
\end{proof}

\begin{lemma}[Extended Fourier window]
\label{lem:extended-window}
There are constants $c_0,c_1,c_2>0$ such that
\[
 |\phi_n(t)|\le e^{-c_2L}
\]
whenever
\[
 c_0\sqrt L\le|t|\le T_n,
 \qquad
 T_n=\frac{c_1L}{(\log L)^2}.
\]
\end{lemma}

\begin{proof}
Choose $u_0>0$.  Since
\[
 \Re\int_0^1e^{iux}\dd x=\frac{\sin u}{u},
\]
there is $\eta>0$ such that this real part is at most $1-\eta$ for
$|u|\ge u_0$.  Lemma~\ref{lem:log-Riemann-edgeworth} transfers the same gap,
with $\eta/2$, uniformly up to $|u|\le\sqrt L/(\log L)^2$.
Set $u=tL/\sigma_{q,n}$.  The stated $t$-window maps into this $u$-window
and stays outside $(-u_0,u_0)$ after suitable choices of $c_0,c_1$.  Since
\[
 \log|\phi_n(t)|=\lambda_n\{\Re M_n(u)-1\}
\]
and $\lambda_n\asymp L$, the conclusion follows.
\end{proof}

\begin{lemma}[Signed Esseen smoothing]
\label{lem:signed-Esseen}
Let $F$ be a distribution function and let $G$ be the cumulative function
of a finite signed measure of total mass one.  Assume that $G$ is absolutely
continuous with density $g\in L^1(\mathbb R)\cap L^\infty(\mathbb R)$,
and assume
$\int |x|\dd F(x)+\int |x||g(x)|\dd x<\infty$.  Write
\[
 \widehat F(t)=\int_{\mathbb R}e^{itx}\dd F(x),
 \qquad
 \widehat G(t)=\int_{\mathbb R}e^{itx}g(x)\dd x.
\]
Then, for every $T>0$,
\begin{equation}
\label{eq:signed-Esseen}
 \sup_x|F(x)-G(x)|
 \le C\int_{-T}^{T}
 \frac{|\widehat F(t)-\widehat G(t)|}{|t|}\dd t
 +\frac{C\|g\|_\infty}{T},
\end{equation}
where the integrand at zero is interpreted by continuity.  The constant is
absolute; monotonicity of $G$ is not required.
\end{lemma}

\begin{proof}
Choose an even nonnegative probability density $K$ such that
$\widehat K$ is supported on $[-1,1]$ and
$\int |x|K(x)\dd x<\infty$; a normalized fourth power of a sinc function
has these properties.  Put $K_T(x)=TK(Tx)$ and $H=F-G$.  Since the two
underlying signed measures have the same total mass,
$H(-\infty)=H(+\infty)=0$.

We first prove the one-sided smoothing estimate
\begin{equation}
\label{eq:one-sided-smoothing}
 \|H\|_\infty
 \le C\|H*K_T\|_\infty+
 \frac{C\|g\|_\infty}{T}.
\end{equation}
Let $D=\|H\|_\infty$.  If $H(x)\ge D-\varepsilon$, then, for every
$z\ge0$, monotonicity of $F$ and the Lipschitz bound for $G$ give
$H(x+z)\ge H(x)-\|g\|_\infty z$.  Choose $c>0$ so that
$p:=\int_{-\infty}^cK(u)\dd u>1/2$, and evaluate the convolution at
$x+c/T$.  After the change of variables $u=Ty$, the region $u\le c$
gives the preceding lower bound, while the complementary region is bounded
below by $-D$.  Hence
\[
 (H*K_T)(x+c/T)
 \ge (2p-1)D-p\varepsilon-
 \frac{\|g\|_\infty}{T}
 \int_{u\le c}(c-u)K(u)\dd u.
\]
Letting $\varepsilon\downarrow0$ bounds the positive maximum of $H$.
For a point where $H$ is near $-D$, use instead
$H(x-z)\le H(x)+\|g\|_\infty z$ for $z\ge0$ and evaluate at $x-c/T$.
This bounds the negative minimum and proves
\eqref{eq:one-sided-smoothing}.

Let $\mu=\dd F-g(x)\dd x$, a finite signed measure of total mass zero.
The first-moment assumption implies $H\in L^1(\mathbb R)$: on each
half-line, integrate the corresponding tail bound
$|H(x)|\le |\mu|((x,\infty))$ or
$|H(x)|\le |\mu|(({-}\infty,x])$.  Integration by parts therefore gives
\[
 \widehat H(t)=
 \frac{\widehat F(t)-\widehat G(t)}{-it},
 \qquad t\ne0.
\]
Since $\widehat K(t/T)$ is supported on $[-T,T]$, ordinary Fourier
inversion gives
\[
 (H*K_T)(x)=\frac1{2\pi}
 \int_{-T}^{T}e^{-itx}
 \frac{\widehat F(t)-\widehat G(t)}{-it}
 \widehat K(t/T)\dd t.
\]
Because $|\widehat K|\le1$, the absolute value is bounded by the integral
in~\eqref{eq:signed-Esseen}, up to an absolute constant.  Combining this
with~\eqref{eq:one-sided-smoothing} proves the lemma.  This is the standard
signed form of Esseen's smoothing argument; compare
\cite[Chapter~VI]{Petrov1975}.
\end{proof}

\begin{theorem}[Independent linearized Poisson Edgeworth expansion]
\label{thm:poisson-edgeworth}
Define
\[
 G_n(x)=\Phi(x)+\frac{\gamma_{q,n}}6(1-x^2)\varphi(x).
\]
Then
\begin{equation}
\label{eq:poisson-edgeworth-rate}
 \sup_x\left|
 \Pp\{X_n\le x\}-G_n(x)
 \right|
 \le C\frac{(\log L)^2}{L}.
\end{equation}
Consequently, uniformly in $x$,
\begin{equation}
\label{eq:poisson-edgeworth-asymp}
 \Pp\{X_n\le x\}
 =\Phi(x)-\frac{\sqrt3}{8}(x^2-1)\varphi(x)L^{-1/2}
 +o(L^{-1/2}).
\end{equation}
\end{theorem}

\begin{proof}
The signed density of $G_n$ is
\[
 g_n(x)=G_n'(x)=\varphi(x)
 \left[1+\frac{\gamma_{q,n}}6(x^3-3x)\right].
\]
It belongs to $L^1\cap L^\infty$, has integral one and a finite first
absolute moment, and satisfies
$\sup_n\|g_n\|_\infty<\infty$.  The compound-Poisson variable $X_n$
also has a finite first absolute moment.  Its Fourier transform is
$\widehat G_n$ from Lemma~\ref{lem:edgeworth-low}.  Combine
Lemmas~\ref{lem:edgeworth-low} and~\ref{lem:extended-window}; on the
extended portion the Gaussian approximant is also exponentially small.
Thus
\[
 \int_{-T_n}^{T_n}
 \frac{|\phi_n(t)-\widehat G_n(t)|}{|t|}\dd t\le C/L.
\]
Lemma~\ref{lem:signed-Esseen} and
$T_n^{-1}=O((\log L)^2/L)$ prove
\eqref{eq:poisson-edgeworth-rate}.  Substitute
\eqref{eq:q-skewness} to obtain
\eqref{eq:poisson-edgeworth-asymp}.
\end{proof}

\section{Transfer to the full linearized Luce additive statistic}
\label{sec:linearized-transfer}

Let
\[
 A_{n,y}^\circ=\sum_{r\in\mathcal I_n}q_y(r)C_{n,r},
 \qquad
 T_n^\sharp=A_{n,y}^\circ+LK_n^+.
\]

\begin{lemma}[Second moment of the upper-cycle mark]
\label{lem:upper-mark}
One has
\[
 \Ee(K_n^+)^2\le C_\kappa(\log L)^2.
\]
\end{lemma}

\begin{proof}
For $U_n<r\le n/4$, the one- and two-cycle factorial estimates give the
usual linear-statistic second-moment bound with weight one; the relevant
harmonic mass is $O(\log(n/U_n))=O(\log L)$.  There are deterministically at
most three cycles longer than $n/4$.  Splitting at $n/4$ proves the result.
\end{proof}

\begin{proposition}[Edgeworth expansion for the marked principal statistic]
\label{prop:marked-edgeworth}
Uniformly in $x$,
\begin{equation}
\label{eq:marked-edgeworth}
 \Pp\left\{
 \frac{T_n^\sharp-\Ee T_n^\sharp}{\sigma_{q,n}}\le x
 \right\}
 =G_n(x)+O_\kappa((\log L)^2/L).
\end{equation}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:poly-pp}, the joint law of the core vector and $K_n^+$
is polynomially close to a product of the Poisson core and an independent
copy $\widetilde K_n^+$ of the mark.  Moreover, the one-switch identity and
Proposition~\ref{prop:poly-block} give
\[
 |\Ee A_{n,y}^\circ-\mu_{q,n}|\le C_{\kappa,Q}L^{-Q}.
\]
It therefore suffices to study
\[
 Y_n+L(\widetilde K_n^+-\Ee K_n^+).
\]
Put
\[
 Z_n=\frac{L(\widetilde K_n^+-\Ee K_n^+)}{\sigma_{q,n}}.
\]
Then $\Ee Z_n=0$ and, by Lemma~\ref{lem:upper-mark},
\[
 \Ee Z_n^2\le C_\kappa\frac{(\log L)^2}{L}=o(L^{-1/2}).
\]
The functions $G_n$ have uniformly bounded second derivatives, so Taylor's
theorem gives
\[
 \sup_x|\Ee G_n(x-Z_n)-G_n(x)|\le C\Ee Z_n^2=O_\kappa((\log L)^2/L).
\]
Convolving Theorem~\ref{thm:poisson-edgeworth} with the independent mark,
and then using polynomial total variation and the negligible mean mismatch,
proves~\eqref{eq:marked-edgeworth}.
\end{proof}

Write
\[
 A_{n,y}=\sum_{r=1}^nq_y(r)C_{n,r}=T_n^\sharp+D_{n,y},
\]
where
\[
 D_{n,y}=\sum_{r\le b_n}q_y(r)C_{n,r}
 +\sum_{r>U_n}(q_y(r)-L)C_{n,r}.
\]

\begin{lemma}[Omitted linearized additive terms]
\label{lem:omitted-linearized}
Let $W=n/8$.  There is a decomposition
\[
 D_{n,y}=D_{n,y}^{\mathrm{sm}}+D_{n,y}^{\mathrm{bd}}
\]
such that
\[
 \Ee|D_{n,y}^{\mathrm{sm}}|^2\le C_\kappa(\log L)^4,
 \qquad
 \|D_{n,y}^{\mathrm{bd}}\|_\infty\le C y.
\]
\end{lemma}

\begin{proof}
Take $D^{\mathrm{sm}}$ over $r\le b_n$ and $U_n<r\le W$, and take the
remaining $r>W$ contribution as $D^{\mathrm{bd}}$.  The short range is
bounded by the linear-statistic second-moment inequality with weight
$\log r$, giving $O((\log L)^4)$.

For $U_n<r\le W$,
\[
 |q_y(r)-L|\le L-\log r+g_y(r).
\]
Harmonic integration gives
\[
 \sum_{U_n<r\le W}\frac{L-\log r}{r}=O((\log L)^2),
 \qquad
 \sum_{U_n<r\le W}\frac{(L-\log r)^2}{r}=O((\log L)^3).
\]
Also
\[
 \sum_{U_n<r\le W}\frac{g_y(r)}r=O((\log L)^2).
\]
Expanding $g_y(r)^2$ and summing first over multiples of
$\lcm(m,m')$ gives
\[
 \sum_{U_n<r\le W}\frac{g_y(r)^2}{r}
 \le C\log L
 \sum_{m,m'\le y}\frac{\Lambda(m)\Lambda(m')}{\lcm(m,m')}
 =O((\log L)^3).
\]
Here the double prime-power sum is $O((\log y)^2)$: different prime bases
factor, and equal prime bases are summed by the larger exponent.  Since four
lengths in this range have total at most $n/2$, the fixed-order factorial
bound gives the stated second moment.

Finally, at most seven cycles have length greater than $W$, and for such
$r$,
\[
 |q_y(r)-L|\le\log8+\psi(y)\le Cy.
\]
This proves the bounded part.
\end{proof}

\section{Audit gate IV: the centered nonlinear arithmetic remainder}
\label{sec:remainder-gate}

For all cycle lengths define
\[
 \widehat D_{n,m}=\sum_{\substack{1\le r\le n\\m\mid r}}C_{n,r}.
\]
The full product--least-common-multiple identity is
\[
 \sum_{r=1}^n(\log r)C_{n,r}-\log O_n
 =\sum_{m\le n}\Lambda(m)(\widehat D_{n,m}-1)_+.
\]
For $m\le y$ use
$(D-1)_+=D-1+\one_{\{D=0\}}$.  This gives the exact linearization
\begin{equation}
\label{eq:exact-linearization}
 \log O_n=A_{n,y}+\psi(y)-V_{n,y}-H_{n,y},
\end{equation}
where
\[
 V_{n,y}=\sum_{m\le y}\Lambda(m)\one_{\{\widehat D_{n,m}=0\}},
 \qquad
 H_{n,y}=\sum_{m>y}\Lambda(m)(\widehat D_{n,m}-1)_+.
\]
The vacancy term is deterministically bounded by
\begin{equation}
\label{eq:vacancy-bound}
 0\le V_{n,y}\le\psi(y)\le Cy.
\end{equation}

\subsection{The core large-prime-power correction}

Let
\[
 D_{n,m}^\circ=\sum_{\substack{r\in\mathcal I_n\\m\mid r}}C_{n,r},
 \qquad
 H_{n,y}^\circ=\sum_{m>y}\Lambda(m)(D_{n,m}^\circ-1)_+.
\]
Define $D_{n,m}^P$ and $H_{n,y}^P$ from the independent Poisson core.

\begin{lemma}[Product-Poisson Poincar\'e inequality]
\label{lem:product-poisson-poincare}
Let $N_i$ be independent Poisson variables with means $\lambda_i$.  For
every square-integrable function $F$,
\[
 \Var F(N)\le\sum_i\lambda_i\Ee
 \bigl|F(N+e_i)-F(N)\bigr|^2.
\]
\end{lemma}

\begin{proof}
By tensorization of conditional variance it suffices to prove the
one-dimensional inequality.  Let $(P_t)_{0\le t\le\lambda}$ be a unit-rate
Poisson process and put $Z=P_\lambda$.  For bounded $f$, the Doob martingale
$M_t=\Ee[f(P_\lambda)\mid\mathcal F_t]$ has jump amplitude
\[
 P_{\lambda-t}(\Delta f)(P_{t-}),
 \qquad \Delta f(k)=f(k+1)-f(k),
\]
where $P_s$ also denotes the Poisson semigroup.  The predictable quadratic
variation identity and Jensen's inequality give
\begin{align*}
 \Var f(Z)
 &=\Ee\int_0^\lambda
   \bigl|P_{\lambda-t}(\Delta f)(P_t)\bigr|^2\dd t\\
 &\le\int_0^\lambda
   \Ee P_{\lambda-t}(|\Delta f|^2)(P_t)\dd t
 =\lambda\Ee|\Delta f(Z)|^2.
\end{align*}
Approximation proves the result for every square-integrable $f$, and
successive conditioning over the independent coordinates gives the stated
product inequality.
\end{proof}

\begin{lemma}[Poisson Poincar\'e bound for the core correction]
\label{lem:poisson-poincare-H}
One has
\begin{equation}
\label{eq:poisson-H-variance}
 \Var(H_{n,y}^P)
 \le C\left[
 L^3\frac{\log y}{y^2}+L^2\frac{\log y}{y}
 \right]
 \le C V_L.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:product-poisson-poincare} gives
\[
 \Var F(N)\le\sum_r a_{n,r}\Ee|F(N+e_r)-F(N)|^2.
\]
Here adding one $r$-cycle changes $H_{n,y}^P$ by
\[
 \sum_{\substack{m>y\\m\mid r}}\Lambda(m)
 \one_{\{D_{n,m}^P\ge1\}}.
\]
Put
\[
 \alpha_m^P=\sum_{\substack{r\in\mathcal I_n\\m\mid r}}a_{n,r}
 \le CL/m.
\]
For $\ell=\lcm(m,m')$,
\[
 \Ee[D_{n,m}^PD_{n,m'}^P]
 =\alpha_m^P\alpha_{m'}^P+\alpha_\ell^P.
\]
Bounding the two occupancy indicators by this product gives
\[
 \Var(H_{n,y}^P)
 \le C\sum_{m,m'>y}\Lambda(m)\Lambda(m')
 \left(\frac{L^3}{mm'\ell}+\frac{L^2}{\ell^2}\right).
\]
Apply Lemma~\ref{lem:lcm-sums}.
\end{proof}

\begin{lemma}[Transfer of the core variance]
\label{lem:core-H-transfer}
One has
\[
 \Var(H_{n,y}^\circ)\le C_\kappa V_L.
\]
\end{lemma}

\begin{proof}
The identification-graph proof of
Lemma~\ref{lem:G-large-all-moments}, with the present cutoff $y$, gives for
every fixed $k$
\[
 \Ee(H_{n,y}^\circ)^k+\Ee(H_{n,y}^P)^k
 \le C_{\kappa,k} L^{11k/10}(\log L)^k.
\]
Indeed, a graph with $v\le2k$ vertices contributes $L^vy^{-S}$ with
$S\ge v/2$, times at most $(\log L)^k$. Since $y\ge L^{9/10}$
eventually, $L^vy^{-S}\le L^{11v/20}\le L^{11k/10}$.

Choose the core cutoff for exponent $Q=12$ in Theorem~\ref{thm:poly-pp}
and cap both corrections at $L^2$. The errors in comparing the capped
first and second moments are $O(L^{2-Q})$ and $O(L^{4-Q})$ respectively.
The eighth moment bounds their omitted tails of orders $j=1,2$ by
$O_\kappa(L^{44/5-2(8-j)}(\log L)^8)$. Thus the first moments differ by
$o(L^{-2})$ and the second moments by $o(1)$. Each mean is $O(L^2)$,
so the variances differ by $o(1)$.
Apply Lemma~\ref{lem:poisson-poincare-H}.
\end{proof}

\subsection{Adding the omitted submacroscopic cycles}

Let
\[
 \mathcal O_n=\{1\le r\le W:r\notin\mathcal I_n\},
 \qquad W=n/8,
\]
and
\[
 E_{n,m}=\sum_{\substack{r\in\mathcal O_n\\m\mid r}}C_{n,r}.
\]
Let $H_{n,y}^{\mathrm{sub}}$ be the large-prime correction formed from all
cycles of length at most $W$.

\begin{lemma}[Submacroscopic remainder variance]
\label{lem:sub-H-variance}
One has
\[
 \Var(H_{n,y}^{\mathrm{sub}})
 \le C_\kappa V_L.
\]
\end{lemma}

\begin{proof}
For integers $a,b\ge0$,
\[
 (a+b-1)_+-(a-1)_+\le ab+\frac12(b)_2.
\]
Hence
\[
 0\le H_{n,y}^{\mathrm{sub}}-H_{n,y}^\circ\le J_1+J_2,
\]
where
\[
 J_1=\sum_{m>y}\Lambda(m)D_{n,m}^\circ E_{n,m},
 \qquad
 J_2=\frac12\sum_{m>y}\Lambda(m)(E_{n,m})_2.
\]
Put
\[
 \alpha_m=\sum_{\substack{r\in\mathcal I_n\\m\mid r}}\frac1r\le CL/m,
 \qquad
 \beta_m=\sum_{\substack{r\in\mathcal O_n\\m\mid r}}\frac1r
 \le C\frac{\log L}{m}.
\]
Every length is at most $W$, so the factorial-functional bound applies to
all configurations of at most four selected cycles.  Expanding $J_1^2$ by
the equality pattern of its two core--omitted pairs gives, with
$\ell=\lcm(m,m')$,
\begin{align*}
 \Ee J_1^2\le C_\kappa\sum_{m,m'>y}\Lambda(m)\Lambda(m')\bigl[
 &\alpha_m\beta_m\alpha_{m'}\beta_{m'}
 +\beta_\ell\alpha_m\alpha_{m'}\\
 &+\alpha_\ell\beta_m\beta_{m'}
 +\alpha_\ell\beta_\ell\bigr].
\end{align*}
Similarly,
\[
 \Ee J_2^2\le C_\kappa\sum_{m,m'>y}\Lambda(m)\Lambda(m')
 \left[\beta_m^2\beta_{m'}^2
 +\beta_\ell\beta_m\beta_{m'}+\beta_\ell^2\right].
\]
Using $\sum_{m>y}\Lambda(m)/m^2=O(1/y)$ and
Lemma~\ref{lem:lcm-sums}, the sum of both expressions is bounded by
a constant times
\[
 \frac{L^2(\log L)^2}{y^2}
 +\frac{L^2\log L\log y}{y^2}
 +\frac{L\log L\log y}{y}.
\]
These terms represent four distinct vertices, a shared vertex, and two
shared vertices, respectively. Each is $O(V_L)$.  Combine with Lemma~\ref{lem:core-H-transfer}.
\end{proof}

\subsection{The macroscopic increment}

Let $D_{n,m}^{\mathrm{mac}}$ count cycles of length greater than $W=n/8$,
and define $H_{n,y}^{\mathrm{mac}}$ as the increase in $H_{n,y}$ when these
cycles are added to the submacroscopic configuration.

\begin{lemma}[Residual-gap harmonic sum]
\label{lem:residual-gap-sum}
Let $T=b_n$, $W=n/8$, and $d\ge1$.  Uniformly in $N\le n$,
\[
 \sum_{\substack{W<r\le N-T\\d\mid r}}
 \frac{n}{r(N-r)}
 \le C\left(\frac Ld+\frac1T\right).
\]
Also
\[
 \sum_{\substack{r\le n\\d\mid r}}\frac1r\le\frac{CL}{d},
 \qquad
 \sum_{\substack{W<r\le n\\d\mid r}}\frac1r\le\frac C d.
\]
\end{lemma}

\begin{proof}
Since a contributing $r$ is greater than $n/8$, one has $n/N\le8$, and
\[
 \frac{n}{r(N-r)}\le C\left(\frac1r+\frac1{N-r}\right).
\]
The first progression has bounded logarithmic range and mass $O(1/d)$.  In
the second put $t=N-r$.  Then $t\ge T$ and lies in one residue class modulo
$d$, so its mass is at most $1/T+(C/d)\log(n/T)$.  The remaining assertions
are ordinary harmonic summation.
\end{proof}

\begin{lemma}[Macroscopic remainder variance]
\label{lem:macro-H-variance}
One has
\[
 \Var(H_{n,y}^{\mathrm{mac}})
 \le C_\kappa V_L.
\]
\end{lemma}

\begin{proof}
There are at most seven cycles longer than $W$, and adding one cycle changes
the correction by at most its logarithm.  Hence
\begin{equation}
\label{eq:Hmac-bounded}
 0\le H_{n,y}^{\mathrm{mac}}\le7L.
\end{equation}
For
\[
 \omega_y(r,s)=\sum_{\substack{m>y\\m\mid r,\ m\mid s}}\Lambda(m),
\]
the elementary inequality used in the preceding proof gives
$H_{n,y}^{\mathrm{mac}}\le J_{n,y}$, where, up to a fixed multiplicity,
\[
 J_{n,y}=\sum_{\substack{C\ne D\\\max\{|C|,|D|\}>W}}
 \omega_y(|C|,|D|).
\]
The square of $J_{n,y}$ contains at most four distinct cycle vertices.

Let $\mathcal G_n=\{K_n^\circ\ge5\}$.  Every monomial in
$J_{n,y}^2$ selects at most four distinct cycles.  On $\mathcal G_n$ at
least one core cycle is therefore unselected; its length is at least
$b_n=T$.  Hence a selected length tuple with total $R$ contributes on
$\mathcal G_n$ only if $R\le n-T$.  More explicitly,
\begin{equation}
\label{eq:macro-indicator-drop}
 \Ee\left[
 \mathcal C_n(r_1,\ldots,r_q)\one_{\mathcal G_n}
 \right]
 \le
 \one_{\{R\le n-T\}}
 \frac{C_{\kappa,q}n}{r_1\cdots r_q(n-R)},
 \qquad q\le4.
\end{equation}
Indeed, the left side vanishes when $R>n-T$; when $R\le n-T$ we drop the
indicator and apply the exact multi-clock identity and its first-moment
bound.

Expand the two edge weights by prime powers $m,m'>y$ and put
$\ell=\lcm(m,m')$.  There are three identification graphs.  We spell out
the residual-gap summations, dropping only constraints whose removal
increases the sums.

For the two-vertex graph the two edges are parallel, so both selected
lengths are multiples of $\ell$, and at least one is greater than $W$.
By symmetry choose the first one to be macroscopic.  Fixing the second
length and applying Lemma~\ref{lem:residual-gap-sum} to the first gives
\begin{align*}
 \mathcal S_2(m,m')
 &\le C\sum_{\substack{r_2\le n\\\ell\mid r_2}}
 \frac1{r_2}
 \left(\frac L\ell+\frac1T\right)
 \le C\left(\frac{L^2}{\ell^2}
 +\frac{L}{T\ell}\right).
\end{align*}

For the three-vertex path, the vertex moduli are $m,\ell,m'$.  If the
middle vertex is macroscopic, applying the residual-gap lemma there and
ordinary harmonic bounds at the two outer vertices gives
\[
 \frac Lm\frac L{m'}
 \left(\frac L\ell+\frac1T\right).
\]
If the middle vertex is not macroscopic, both outer vertices must be
macroscopic.  Applying the residual-gap lemma to one outer vertex and the
bounded-range macroscopic harmonic bound to the other gives the smaller
quantity
\[
 C\frac L\ell\frac1{m'}
 \left(\frac Lm+\frac1T\right)
\]
(up to exchanging $m,m'$).  Thus
\[
 \mathcal S_3(m,m')\le C\left(\frac{L^3}{mm'\ell}
 +\frac{L^2}{Tmm'}\right).
\]

For the four-vertex graph the two edges are disjoint and each has a
macroscopic endpoint.  Choose one macroscopic endpoint of each edge, apply
the residual-gap lemma to the first, the bounded-range macroscopic harmonic
bound to the second, and ordinary harmonic bounds to the two remaining
vertices.  Summing over the finitely many choices yields
\[
 \mathcal S_4(m,m')\le C\left(\frac{L^3}{m^2m'^2}
 +\frac{L^2}{T}\left(\frac1{mm'^2}+\frac1{m^2m'}\right)\right).
\]

Besides Lemma~\ref{lem:lcm-sums}, use
\[
 \sum_{m>y}\frac{\Lambda(m)}{m^2}=O(1/y),
 \qquad
 \sum_{m\le n}\frac{\Lambda(m)}m=O(L),
\]
and
\[
 \sum_{m,m'\le n}
 \frac{\Lambda(m)\Lambda(m')}{\lcm(m,m')}=O(L^2).
\]
For unequal prime bases the last sum factorizes into two copies of
$\sum_{m\le n}\Lambda(m)/m$.  For equal prime bases it is bounded by
$C\sum_{p\le n}(\log p)^2/p=O(L^2)$, proving the last estimate.
The three graph contributions are respectively bounded by
\begin{align*}
 &C\left( L^2\frac{\log y}{y}+\frac{L^3}{T}\right),\\
 &C\left(
 L^3\frac{\log y}{y^2}+\frac{L^4}{T}\right),\\
 &C\left(
 \frac{L^3}{y^2}+\frac{L^3}{Ty}\right).
\end{align*}
Since $T=b_n\asymp L^3$ and $y\asymp L^{9/10}(\log L)^{1/5}$,
their sum is $O_\kappa(V_L)$.  Hence
\[
 \Ee[J_{n,y}^2\one_{\mathcal G_n}]
 \le C_\kappa V_L.
\]
On $\mathcal G_n^c$, equations~\eqref{eq:Hmac-bounded} and
Corollary~\ref{cor:core-lower-tail} give a contribution $O(L^{-1})$.
This proves the result.
\end{proof}

\begin{theorem}[Full centered arithmetic remainder]
\label{thm:full-H-variance}
One has
\begin{equation}
\label{eq:full-H-variance}
 \Var(H_{n,y})\le C_\kappa V_L.
\end{equation}
\end{theorem}

\begin{proof}
The full correction is the sum of the submacroscopic correction and its
macroscopic increment.  Apply
$\Var(X+Y)\le2\Var X+2\Var Y$ together with
Lemmas~\ref{lem:sub-H-variance} and~\ref{lem:macro-H-variance}.
\end{proof}

\section{Final perturbation transfer}
\label{sec:final-edgeworth}

\begin{proof}[Proof of Theorem~\ref{thm:edgeworth-order}]
By~\eqref{eq:exact-linearization} and the definition of $D_{n,y}$,
\[
 \log O_n-m_n
 =(T_n^\sharp-\Ee T_n^\sharp)+\mathcal R_n,
\]
where
\[
 \mathcal R_n=(D_{n,y}-\Ee D_{n,y})
 -(V_{n,y}-\Ee V_{n,y})
 -(H_{n,y}-\Ee H_{n,y}).
\]
The deterministic terms $D_{n,y}^{\mathrm{bd}}$ and $V_{n,y}$, including
their centering, cost at most $Cy$. For the two random terms use a
threshold $y$ for each. Lemma~\ref{lem:omitted-linearized},
Theorem~\ref{thm:full-H-variance}, and Chebyshev's inequality give
\begin{equation}
\label{eq:remainder-strong}
 \Pp\{|\mathcal R_n|>C' y\}
 \le C_\kappa\frac{(\log L)^4+V_L}{y^2}
 =O_\kappa(e_L).
\end{equation}
The shift on the normalized scale satisfies
$\delta_n=C'y/\sigma_{q,n}=O(e_L)$. This choice of $y$ balances the shift
against the leading variance term $L^3\log y/y^4$ in the tail probability.
Put $\tau_n=C'y$.

Let $F_n$ be the distribution function of
$(T_n^\sharp-\Ee T_n^\sharp)/\sigma_{q,n}$.  For every $x$,
\[
 F_n(x-\delta_n)-\Pp\{|\mathcal R_n|>\tau_n\}
 \le
 \Pp\left\{\frac{\log O_n-m_n}{\sigma_{q,n}}\le x\right\}
 \le
 F_n(x+\delta_n)+\Pp\{|\mathcal R_n|>\tau_n\}.
\]
The Edgeworth approximants $G_n$ have uniformly bounded derivatives.
Proposition~\ref{prop:marked-edgeworth} and
\eqref{eq:remainder-strong} therefore imply
\[
 \sup_x\left|
 \Pp\left\{\frac{\log O_n-m_n}{\sigma_{q,n}}\le x\right\}-G_n(x)
 \right|=O_\kappa(e_L).
\]
Use~\eqref{eq:q-skewness}.  Finally,
\[
 \frac{\sigma_{q,n}}{\sqrt{L^3/3}}
 =1+O\!\left(\frac{\log L}{L}\right)
 =1+O(e_L),
\]
and the normal and Edgeworth terms have bounded scale derivatives.  This
proves~\eqref{eq:edgeworth-main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-order}]
The Edgeworth correction is uniformly $O(L^{-1/2})$ and
$e_L=o(L^{-1/2})$.  Apply Theorem~\ref{thm:edgeworth-order}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp-lower}]
The supremum of $|(1-x^2)\varphi(x)|$ is $\varphi(0)$. Its other
nonzero extrema occur at $x=\pm\sqrt3$, where the magnitude is
$2e^{-3/2}\varphi(0)$. Taking supremum norms in
\eqref{eq:edgeworth-main} changes the leading norm by at most the uniform
error.
\end{proof}

\section{Scope, centering, and further questions}

The endpoint and Edgeworth theorems use the exact mean $m_n$.  The currently
available estimate
\[
 |m_n-\tfrac12L^2|=O_\kappa(L\log L)
\]
is negligible for every $L^{-1/2+\varepsilon}$ rate but not at the sharp
scale.  An explicit deterministic center in
Theorem~\ref{thm:edgeworth-order} must approximate $m_n$ to $o(L)$; its
determination remains separate from normal approximation.

The fixed-moment hierarchy remains useful even after the endpoint theorem.
It is derived from weaker square-root-depth input, provides independent
checks at $k=1,2,3$, and supplies the finite-order graph bounds used in the
centered remainder proof.  What fails at the endpoint is not fixed-order
switching itself, but the generic $L^k$ perturbation inequality applied
before prime-power linearization.

Natural next questions include an explicit second-order center, a second
Edgeworth term, a local limit theorem, and multivariate Edgeworth expansions
for the cycle-count/order field.

\begin{remark}[Status and dependency audit]
The checkpoint hierarchy, polynomial passive-mark approximation, sharp
Berry--Esseen theorem, and first Edgeworth expansion are proved from two
source interfaces: the quantitative switching ODE used in the original
proxy proof, and the free-depth finite-endpoint theorem of
\cite{LongSwitch2026}.  The latter is used only through
Input Theorem~\ref{input:free-depth}; all Campbell--Stein, Fourier,
linearization, graph, and perturbation arguments are contained in this
supplement.  No growing-order multi-clock estimate, residual-uniform
factorial theorem, or macroscopic local law is assumed.
\end{remark}

\paragraph{Authorship and review.}
The text combines human and AI-assisted writing. The author reports partial
human understanding of the contribution. GPT and Claude assisted during
development, and Codex assisted with the December proof audit, revisions,
and extensions.

\end{document}